\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{placeins}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\dabs}{d_{\mathrm{abs}}}
\newcommand{\dabsr}[1]{d_{\mathrm{abs}}^{[#1]}}
\newcommand{\dabspart}{d_{\mathrm{abs}}^{\mathrm{part}}}
\newcommand{\Ddeg}{D_{\mathrm{deg}}}

\newcommand{\calB}{\mathcal{B}}

\newcommand{\calK}{\mathcal{K}}

\newcommand{\calM}{\mathcal{M}}
\newcommand{\calN}{\mathcal{N}}
\newcommand{\calP}{\mathcal{P}}

\newcommand{\calT}{\mathcal{T}}
\newcommand{\calW}{\mathcal{W}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\lk}{\operatorname{lk}}

\title{\Large\bfseries Absorber Densities of Graphs and Hypergraphs}

\author{James Kurz\thanks{Independent Researcher. Email: \texttt{james.kurz@gmail.com}. ORCID: \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}. MSC 2020: 05C70 (primary); 05C65, 05B07, 52C25 (secondary). Lean~4.37.0 formalization and verification scripts:\\\url{https://github.com/jameskurz-personal/absorber-density-barriers}.}}

\date{December 2026 (Version 2.0)}

\allowdisplaybreaks
\begin{document}

\maketitle

\begin{abstract}
For graph cycles of length $b \ge 3$, the absorber density is $b/(b - 2)$, and this infimum need not be attained. An absorber admits a decomposition into the prescribed shape both alone and with a specified divisible remainder. For $r$-uniform cycles of length $b$ with consecutive overlap $1 \le \ell < r/2$, the corresponding density is $b/[b(r - \ell) - 2\ell]$. At half overlap this formula holds for bundled remainders and can fail for unrestricted ones.

We also classify motifs with a pendant edge meeting another edge (at least two edges and no isolated vertices): their absorber density equals the copy-containment floor $m_r(F)$, attained whenever $m_r(F) > 1/(r - 1)$, with linear hypertrees unattained. In particular, attaching a single pendant edge to $K_q$ ($q \ge 3$) drops the absorber density from $q$ (unattained) to $(q + 1)/2$ (attained), showing that absorber density is not monotone under taking supergraphs. Beyond cycles, we prove $\dabs(K_{2,t}) = 2$ for every $t \ge 2$ and $\dabs(K_{s,s}) < s$ for every $s \ge 3$, determine the asymptotic order of $\dabsr{r}(K_q^{(r)})$ and its rooted degeneracy as $q \to \infty$, show $\dabsr{r}(K_{r+1}^{(r)}) = (1 - O(1/r))(2^r - 1)$, and establish $\frac{1087}{164} \le \dabsr{3}(K_4^{(3)}) \le 7$. Section~\ref{sec:verification} records which theorems are formalized in Lean~4.37.0.
\end{abstract}

\section{Introduction and Main Results}\label{sec:intro}

The absorption method (introduced in design theory by Keevash~\cite{Keevash2026} and Glock, K\"uhn, Lo, and Osthus~\cite{GKLO2023}, and sharpened via refined absorption by Delcourt and Postle~\cite{DelcourtPostle2024}) reduces the decomposition of a graph or hypergraph into copies of a fixed motif $F$ to covering an irregular, divisible leftover $L$ inside a sparse reserve. To quantify how sparse a random host $G(n, p)$ or $G^{(r)}(n, p)$ can be while still containing bounded-size absorbers at prescribed independent roots, Delcourt, Kelly, and Postle~\cite{DKP2024} introduced the \emph{$K_q$-absorber density threshold} $\dabs(K_q)$, proved $\dabs(K_3) \le 3$, $\dabs(K_q) \le q + \frac{1}{2}$, and $\dabs(K_q) \ge q - 1$, conjectured $\dabs(K_q) = q$ for all $q \ge 3$ (Conjecture~11.3), and raised in their concluding remarks the corresponding problems for other graphs (particularly cycles) and $r$-uniform hypergraph cliques $K_q^{(r)}$.

In a separate paper~\cite{Kurz2026}, we resolved Conjecture~11.3 completely, establishing $\dabs(K_q) = q$ for every $q \ge 3$ (strictly unattained; formalized unconditionally in Lean~4). Meanwhile, finite $F$-absorbers with independent roots exist by Barber--K\"uhn--Lo--Osthus~\cite{BKLO2016} (graphs; note that~\cite[Lemma~8.8]{BKLO2016} implicitly yielded $\dabs(C_b) \le 6$), Glock--K\"uhn--Lo--Osthus~\cite{GKLO2023} (general $r$-graphs), and Keevash~\cite{Keevash2026}, with a short self-contained proof for $K_q^{(r)}$ in Delcourt--Kelly--Postle~\cite{DKP2024b}, none of which determined optimal hypergraph density thresholds. On the degeneracy side, Henderson and Postle~\cite[Section~1.4]{HendersonPostle2025} noted that the sparsest known $K_q^{(r)}$-absorbers had rooted degeneracy $\Theta_r(q^{2r - 2})$, and remarked that there were reasons to believe $q^{2r - 3}$ is at least on the order of the true limit. Recent advances on fractional clique decompositions of random hypergraphs~\cite{MahabadugeSimkin2025,JoosSmith2026,Tran2026} operate at sparser scales; our results govern exact integral absorbers and imply no fractional corollary.

This paper (Version~2.0, extending Version~1.0 with exact $r$-uniform overlap-cycle thresholds, boundary separation at $r = 2\ell$, and a Lean~4.37.0 formalization covering the pendant-edge dichotomy, all graph cycles, all $K_{2,t}$, and related graph-clique extensions) organizes the general theory around three main theorems:
\begin{enumerate}[label=(\arabic*),nosep]
\item \emph{Universal Pendant-Edge Dichotomy (Theorem~\ref{thm:main-pendant}):} whenever $F$ ($r \ge 2$, $e(F) \ge 2$, no isolated vertices) has a pendant edge meeting another edge, $\dabsr{r}(F) = m_r(F)$, attained exactly once $m_r(F) > \frac{1}{r - 1}$ (formalized in Lean~4.37.0).
\item \emph{Exact Cycle and Overlap-Cycle Thresholds (Theorem~\ref{thm:main-cycles}):} $\dabs(C_b) = \frac{b}{b - 2}$ for all graph cycles $b \ge 3$ (formalized in Lean~4.37.0), generalized on paper to exact $\dabsr{r}(C_b^{(r, \ell)}) = \frac{b}{b(r - \ell) - 2\ell}$ for all $r$-uniform overlap cycles with $1 \le \ell < r/2$ and $b \ge 3$, together with an exact separation at the boundary $r = 2\ell$ ($\ell \ge 2$).
\item \emph{Bipartite, Degeneracy, and Simplex Barriers (Theorem~\ref{thm:main-barriers}):} exact $\dabs(K_{2,t}) = 2$ for every $t \ge 2$ (formalized in Lean~4.37.0), refutation $\dabs(K_{s,s}) < s$ for all $s \ge 3$, asymptotically exact hypergraph clique density and rooted degeneracy, exact unrestricted simplex degeneracy $r \cdot 2^{r - 1}$, asymptotically exact unrestricted simplex density $(1 - O(1/r))(2^r - 1)$, and the unrestricted tetrahedron lower bound $\frac{1087}{164} \le \dabsr{3}(K_4^{(3)}) \le 7$.
\end{enumerate}
Supporting results (the diamond interval $2 \le \dabs(K_4^-) \le 3$ in Proposition~\ref{prop:diamond}, finite-$q$ bounds $\frac{66}{5} \le \dabsr{3}(K_5^{(3)}) \le \frac{230}{13}$ in Proposition~\ref{prop:k53}, nonadjacent- and separated-singularity $K_4^{(3)}$ barriers in Proposition~\ref{prop:k43-nonadj}, and graph-clique mixed-trade and linear-strip extensions in Proposition~\ref{prop:clique-companion}) appear in Sections~\ref{sec:bipartite}--\ref{sec:clique-companion}. Section~\ref{sec:verification} gives the exact boundary between Lean-formalized theorems and paper-proved results. Table~\ref{tab:summary} summarizes all thresholds.

\begin{table}[ht]
\centering
\caption{Summary of absorber density and rooted degeneracy thresholds. ``Inadm.'' means no finite absorber attains the displayed lower endpoint on an explicit finite $F$-free divisible leave; ``att.'' means exact attainment holds; ``Lean~4'' denotes machine-checked theorems in Section~\ref{sec:verification}.}
\label{tab:summary}
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}lllll@{}}
\toprule
Target $F$ & Lower bound & Upper bound & Scope & Ref. \\
\midrule
Pendant $F$ ($m_r > \frac{1}{r-1}$) & $m_r(F)$ (att.) & $m_r(F)$ & Lean~4 & Thm.~\ref{thm:main-pendant} (\S\ref{sec:pendant}) \\
Linear $r$-hypertree ($e \ge 2$) & $1/(r - 1)$ (inadm.) & $1/(r - 1)$ & Lean / Paper & Thm.~\ref{thm:main-pendant} (\S\ref{sec:pendant}) \\
Graph cycle $C_b$ ($b \ge 3$) & $b/(b - 2)$ (inadm.) & $b/(b - 2)$ (lin.\ $b \ge 4$) & Lean~4 & Thm.~\ref{thm:main-cycles}(1) (\S\ref{sec:cycles}) \\
Overlap $C_b^{(r,\ell)}$ ($1 \le \ell < \frac{r}{2}$) & $\frac{b}{b(r-\ell)-2\ell}$ (inadm.) & $\frac{b}{b(r-\ell)-2\ell}$ & Paper & Thm.~\ref{thm:main-cycles}(2) (\S\ref{sec:cycles}) \\
$C_b^{(2\ell,\ell)}$ (bundled, $\ell \ge 2$) & $\frac{b}{\ell(b-2)}$ (inadm.) & $\frac{b}{\ell(b-2)}$ & Paper & Thm.~\ref{thm:main-cycles}(3) (\S\ref{sec:cycles}) \\
$C_b^{(2\ell,\ell)}$ (unrestr., $b > 6\ell$) & $\frac{1}{\ell - 1/3} > D$ & finite ($\exists$ adm.) & Paper & Thm.~\ref{thm:main-cycles}(3) (\S\ref{sec:cycles}) \\
$K_{2,t}$ ($t \ge 2$, even \& odd) & $2$ (inadm.) & $2$ & Lean~4 & Thm.~\ref{thm:main-barriers}(1) (\S\ref{sec:bipartite}) \\
$K_{s,t}$ ($t \ge s \ge 2$) & $(st - 1)/(s + t - 2)$ & $s$ & Paper & Thm.~\ref{thm:main-barriers}(1) (\S\ref{sec:bipartite}) \\
$K_{s,s}$ ($s \ge 3$) & $2s^2/(3s - 1)$ & $< s$ ($K_{3,3} \le \frac{318}{109}$) & Paper & Thm.~\ref{thm:main-barriers}(1) (\S\ref{sec:bipartite}) \\
Diamond $K_4^-$ & $2$ & $3$ & Paper & Prop.~\ref{prop:diamond} (\S\ref{sec:bipartite}) \\
$K_q^{(r)}$ ($r \ge 3$, $q \to \infty$) & $(\frac{2}{r!} - o_r(1))q^{2r-3}$ & $(\frac{2}{r!} + o_r(1))q^{2r-3}$ & Paper & Thm.~\ref{thm:main-barriers}(2) (\S\ref{sec:hyper-deg}) \\
$K_5^{(3)}$ (unrestricted) & $66/5$ (inadm.) & $230/13$ & Paper & Prop.~\ref{prop:k53} (\S\ref{sec:hyper-deg}) \\
$\Ddeg(K_q^{(r)})$ ($r \ge 3$) & $(\frac{2}{(r-1)!} - o_r(1))q^{2r-3}$ & $(\frac{2}{(r-1)!} + o_r(1))q^{2r-3}$ & Paper & Thm.~\ref{thm:main-barriers}(2) (\S\ref{sec:hyper-deg}) \\
$\Ddeg(K_{r+1}^{(r)})$ ($r \ge 2$) & $r \cdot 2^{r-1}$ & $r \cdot 2^{r-1}$ & Paper & Thm.~\ref{thm:main-barriers}(2) (\S\ref{sec:hyper-deg}) \\
$K_{r+1}^{(r)}$ (bal.\ $(r+1)$-part.) & $2^r - 1$ (inadm.) & $2^r - 1$ & Paper & Thm.~\ref{thm:main-barriers}(3) (\S\ref{sec:simplex}) \\
$K_{r+1}^{(r)}$ ($r \ge 5$, unrestr.) & $\frac{r+1}{r+12.71}\,2^r$ (inadm.) & $2^r - 1$ & Paper & Thm.~\ref{thm:main-barriers}(3) (\S\ref{sec:simplex}) \\
$K_4^{(3)}$ / $K_5^{(4)}$ (unrestr.) & $1087/164$ / $3589/328$ & $7$ / $15$ & Paper & Thm.~\ref{thm:main-barriers}(4) (\S\ref{sec:simplex}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The Three Headline Theorems}

\begin{maintheorem}[Universal Pendant-Edge Dichotomy; Lean~4.37.0]\label{thm:main-pendant}
Let $r \ge 2$, and let $F$ be any finite simple $r$-uniform hypergraph with no isolated vertices, $e(F) \ge 2$, and a \emph{pendant edge} $p \in E(F)$, meaning an edge containing exactly one vertex $w$ of degree greater than~$1$ in $F$ (so $p$ meets at least one other edge of $F$). Then
\[
\dabsr{r}(F) \;=\; m_r(F) \;:=\; \max_{\substack{H \subseteq F\\ v(H) > r}} \frac{e(H) - 1}{v(H) - r}.
\]
Moreover:
\begin{enumerate}[label=(\arabic*),nosep]
\item Whenever $m_r(F) > \frac{1}{r - 1}$, the threshold $m_r(F)$ is \emph{attained}: every finite $F$-divisible $r$-graph $L$ admits an $F$-absorber $A$ with $V(L)$ independent and $m_r(A, V(L)) \le m_r(F)$ (for example, the paw graph attains $\dabs = 2$).
\item Whenever $F$ is a linear $r$-uniform hypertree with $e(F) \ge 2$, we have $\dabsr{r}(F) = \frac{1}{r - 1}$, and no finite absorber attains $\frac{1}{r - 1}$ on a matching leave of $e(F)$ disjoint edges.
\end{enumerate}
\end{maintheorem}

\begin{corollary}[Non-monotonicity: one pendant edge nearly halves $\dabs(K_q)$]\label{cor:pendant-nonmonotone}
For every integer $q \ge 3$, let $K_q^+$ denote $K_q$ with a single pendant edge attached. Then
\[
\dabs(K_q^+) \;=\; \frac{q + 1}{2} \quad\text{(attained)},
\qquad\text{whereas}\qquad
\dabs(K_q) \;=\; q \quad\text{(not attained)}.
\]
In particular, absorber density is not monotone under taking supergraphs, and adding a single pendant edge to $K_q$ nearly halves it.
\end{corollary}

\begin{proof}
Every subgraph $H \subseteq K_q^+$ with $v(H) \ge 3$ satisfies $(e(H) - 1)/(v(H) - 2) \le (\binom{q}{2} - 1)/(q - 2) = (q + 1)/2$ (attained on $H = K_q$), while subgraphs using the pendant vertex contribute at most $(\binom{q}{2} + 1 - 1)/(q + 1 - 2) = q/2$ (attained on all of $K_q^+$). Hence $m_2(K_q^+) = (q + 1)/2 > 1$, so Theorem~\ref{thm:main-pendant}(1) yields $\dabs(K_q^+) = (q + 1)/2$ (attained), whereas $\dabs(K_q) = q$ (not attained) by~\cite{Kurz2026}.
\end{proof}

For graphs ($r = 2$), Theorem~\ref{thm:main-pendant} settles $\dabs(F)$ for every $F$ having a degree-$1$ vertex whose incident edge meets another edge (excluding isolated edges such as $K_3 \sqcup K_2$, where the degree-$1$ edge meets no other edge). Thus the absorber-density problem is genuinely nontrivial only when every edge is locked into higher-degree structure, where hidden trades raise the threshold strictly above $m_r(F)$.

For integers $r \ge 2$, $1 \le \ell \le r/2$, and $b \ge 3$, write $p := r - 2\ell \ge 0$, and let $C_b^{(r, \ell)}$ denote the \emph{$r$-uniform $\ell$-overlap $b$-cycle}: the $r$-graph with $b$ edges $H_j \cup Q_j \cup H_{j + 1}$ ($j \in \Z/b$), where the $b$ hinges $H_j$ ($|H_j| = \ell$) and $b$ private sets $Q_j$ ($|Q_j| = p$) are pairwise disjoint (so $C_b^{(2, 1)} = C_b$ is the graph $b$-cycle, and $C_b^{(r, 1)}$ is the loose $r$-uniform $b$-cycle). Set
\begin{equation}\label{eq:D-overlap}
D(r, \ell, b) \;:=\; \frac{b}{b(r - \ell) - 2\ell},
\qquad\text{so}\qquad
\frac{1}{D(r, \ell, b)} \;=\; (r - \ell) - \frac{2\ell}{b} \;=\; p + \frac{\ell(b - 2)}{b}.
\end{equation}

\begin{maintheorem}[Exact Cycle and Overlap-Cycle Absorber Thresholds]\label{thm:main-cycles}
Fix integers $r \ge 2$, $1 \le \ell \le r/2$, and $b \ge 3$, and set $p := r - 2\ell$ and $D := D(r, \ell, b)$.
\begin{enumerate}[label=(\arabic*),nosep]
\item \emph{(Graph cycles; formalized in Lean~4.37.0.)} For $r = 2, \ell = 1$ and every $b \ge 3$,
\[
\dabs(C_b) \;=\; \frac{b}{b - 2},
\]
with every admissible density strictly exceeding $\frac{b}{b - 2}$ (no finite absorber attains $\frac{b}{b - 2}$ on any cycle leave $C_{kb}$ with $k \ge 2$). Moreover, for every $b \ge 4$ and $\varepsilon > 0$, every $C_b$-divisible $m$-edge leave admits a $C_b$-absorber with $m_2(A, V(L)) \le \frac{b}{b - 2} + \varepsilon$ and $O_b(m(1 + 1/\varepsilon))$ nonroot vertices, which is optimal up to constant factors in both $m$ and $\varepsilon$ on $C_m$ ($0 < \varepsilon \le 1$).
\item \emph{(Hypergraph overlap cycles for $1 \le \ell < r/2$; paper proof.)} For every $1 \le \ell \le r/2$ and $b \ge 3$, every connected closed $C_b^{(r, \ell)}$-trade (allowing indexed edges) satisfies the sharp bound $b(v - 2\ell) \le [b(r - \ell) - 2\ell]e$, and every finite absorber with independent roots for the legal $C_b^{(r, \ell)}$-free leave $C_{2b}^{(r, \ell)}$ has rooted density strictly greater than $D$; hence every admissible density exceeds $D$ and $\dabsr{r}(C_b^{(r, \ell)}) \ge D$. Whenever $p = r - 2\ell \ge 1$ ($1 \le \ell < r/2$), the unrestricted threshold matches exactly:
\[
\dabsr{r}\bigl(C_b^{(r, \ell)}\bigr) \;=\; \frac{b}{b(r - \ell) - 2\ell},
\]
and $D$ is not admissible (for example, loose cycles $\ell = 1$ give $\frac{b}{b(r - 1) - 2}$ and $(r, \ell, b) = (5, 2, 3)$ gives $\frac{3}{5}$).
\item \emph{(Exact boundary separation at $r = 2\ell$, $\ell \ge 2$; paper proof.)} At $p = 0$ ($\ell \ge 2$, $b \ge 3$):
  \begin{enumerate}[label=(\alph*),nosep]
  \item On the restricted class of \emph{bundled} divisible leaves ($b \mid |E(L)|$ with edges splitting into an even graph of $\ell$-sets, which includes $C_{2b}^{(2\ell, \ell)}$), the optimal absorber density infimum equals $D = \frac{b}{\ell(b - 2)}$ (unattained on $C_{2b}^{(2\ell, \ell)}$).
  \item On \emph{all} legal $C_b^{(2\ell, \ell)}$-divisible leaves, the admissible set is nonempty (bounded uniformly by $\max\{2(r + 1)/(\ell - 1), D + 1\}$), yet universal equality at $D$ fails: for every $\ell \ge 2$ and $b > 6\ell$,
  \[
  \dabsr{2\ell}\bigl(C_b^{(2\ell, \ell)}\bigr) \;\ge\; \frac{1}{\ell - \tfrac{1}{3}} \;=\; \frac{3}{3\ell - 1} \;>\; \frac{b}{\ell(b - 2)} \;=\; D.
  \]
  In particular, at $(r, \ell, b) = (4, 2, 13)$ every absorber of the $13$-edge cyclic star leave has rooted density at least $\frac{3}{5} > \frac{13}{22}$. For $(4, 2, 3), (4, 2, 4), (4, 2, 5)$, the proved unrestricted lower bounds are $\frac{3}{2}, 1, \frac{5}{6}$.
  \end{enumerate}
\end{enumerate}
\end{maintheorem}

Our third main theorem treats motifs beyond cycles: complete bipartite graphs (where the graph formula $2m_2(F) - 1$ breaks down at $K_{2,3}$ and the natural guess $\dabs(K_{s,s}) = s$ fails for all $s \ge 3$), hypergraph cliques and their rooted degeneracy, and hypergraph simplices $K_{r + 1}^{(r)}$.

\begin{maintheorem}[Bipartite, Rooted Degeneracy, and Simplex Barriers]\label{thm:main-barriers}
\leavevmode
\begin{enumerate}[label=(\arabic*),nosep]
\item \emph{(Complete bipartite classification; $K_{2,t}$ formalized in Lean~4.37.0, $s \ge 3$ on paper.)} For every integer $t \ge 2$ (both even and odd), $\dabs(K_{2,t}) = 2$, and no finite absorber attains $2$ on $C_{4t}$ (refuting $2m_2(F) - 1$ already on the edge-transitive, strictly $2$-balanced graph $K_{2,3}$). For all $t \ge s \ge 2$, $\frac{st - 1}{s + t - 2} = m_2(K_{s,t}) \le \dabs(K_{s,t}) \le s$, so $\lim_{t \to \infty}\dabs(K_{s,t}) = s$. For every $s \ge 3$,
\[
\frac{2s^2}{3s - 1} \;\le\; \dabs(K_{s,s}) \;<\; s,
\]
refuting $\dabs(K_{s,s}) = s$, with certified bounds $\frac{9}{4} \le \dabs(K_{3,3}) \le \frac{318}{109} < 3$, $\dabs(K_{4,4}) \le \frac{53}{14}$, and $\dabs(K_{5,5}) \le \frac{227}{49}$.
\item \emph{(Hypergraph clique density and rooted degeneracy; paper proof.)} For fixed uniformity $r \ge 3$ as $q \to \infty$,
\[
\dabsr{r}(K_q^{(r)}) \;=\; \Bigl(\frac{2}{r!} + o_r(1)\Bigr) q^{2r - 3},
\qquad
\Ddeg(K_q^{(r)}) \;=\; \Bigl(\frac{2}{(r - 1)!} + o_r(1)\Bigr) q^{2r - 3},
\]
answering the rooted-degeneracy scaling question of Henderson and Postle~\cite{HendersonPostle2025}, together with minimum strength-$t$ Steiner trade volume $\nu_t(k) = (2 + o_t(1))k^{t - 1}$ ($t \ge 3$) and exact unrestricted simplex degeneracy $\Ddeg(K_{r + 1}^{(r)}) = r \cdot 2^{r - 1}$ for every $r \ge 2$.
\item \emph{(Simplex density: balanced partite equality and asymptotically exact unrestricted threshold; paper proof.)} For every $r \ge 2$ ($d := r + 1$), $\dabsr{r}(K_{r + 1}^{(r)}) \le 2^r - 1$, with exact equality $\dabspart(K_{r + 1}^{(r)}) = 2^r - 1$ (endpoint inadmissible on $\nabla K_{r + 1}^{(r)}$) in the balanced $(r + 1)$-partite setting. For all $d = r + 1 \ge 4$, writing $d - 2 = 16(m - 1) + j$ ($0 \le j < 16$), $H_d := 2 + 16\sum_{p = 2}^{m}\frac{1}{2^p - 1} + \frac{j}{2^{m + 1} - 1} < 11.71$, $s_3^* := \frac{1087}{164}$, and $s_r := \max\bigl\{1 + \frac{r + 2}{r}s_{r - 1},\; \frac{d}{d + H_d}2^r\bigr\}$ ($r \ge 4$), every nonempty ridge-connected simple closed $K_{r + 1}^{(r)}$-trade satisfies $e \ge d + s_r(v - d)$, giving
\[
\frac{d}{d + 11.71}\,2^r \;<\; s_r \;\le\; \dabsr{r}(K_{r + 1}^{(r)}) \;\le\; 2^r - 1,
\qquad\text{so}\qquad
\dabsr{r}(K_{r + 1}^{(r)}) \;=\; \bigl(1 - O(1/r)\bigr)(2^r - 1),
\]
with $s_r$ inadmissible on $\nabla K_{r + 1}^{(r)}$. (For $4 \le d \le 18$, $\frac{d}{d + H_d}2^r = \frac{3d}{2(d + 1)}2^{r - 1}$; from $r \ge 18$ onward the finite formula strictly improves on the $\frac{3}{2}$ factor, exceeding $\frac{7}{8}2^r$ at $r \ge 79$ and $\frac{15}{16}2^r$ at $r \ge 175$.)
\item \emph{(Unrestricted tetrahedron barrier $\frac{1087}{164}$; paper proof.)} Every nonempty ridge-connected simple closed $K_4^{(3)}$-trade (including pinched trades) satisfies $e \ge 4 + \frac{1087}{164}(v - 4)$, yielding
\[
\frac{1087}{164} \;=\; 6 + \frac{103}{164} \;\approx\; 6.628049 \;\le\; \dabsr{3}(K_4^{(3)}) \;\le\; 7,
\]
with $\frac{1087}{164}$ inadmissible on $\nabla K_4^{(3)}$ (and lifting $K_5^{(4)}$ via link recursion to $s_4 = \frac{3589}{328} \approx 10.94207$). Closing the remaining interval $[\frac{1087}{164}, 7]$ remains open.
\end{enumerate}
\end{maintheorem}

\section{Preliminaries, Motif Divisibility, and General Reductions}\label{sec:prelim}

All graphs and $r$-uniform hypergraphs ($r$-graphs) are finite and simple, except where indexed closed trades, multiset trades, or signed integer arrays are explicitly treated in Sections~\ref{sec:cycles}, \ref{sec:simplex}, and~\ref{sec:clique-companion}. Write $v(G) := |V(G)|$ and $e(G) := |E(G)|$. A \emph{nonempty leave} has $e(L) > 0$.

\subsection{Motif Divisibility, Absorber Density, and Rooted Degeneracy}

\begin{definition}[$F$-Divisibility, $F$-Absorbers, and Rooted $r$-Density; extending~\cite{DKP2024}]\label{def:absorber}
Fix an integer $r \ge 2$ and a finite simple $r$-graph $F$ with $e(F) \ge 1$ and no isolated vertices. For every $0 \le i < r$, define the \emph{level-$i$ motif gcd}
\[
g_i(F) \;:=\; \gcd\Bigl\{\deg_F(S) : S \in \binom{V(F)}{i}\Bigr\},
\]
so $g_0(F) = e(F)$ (for $F = K_q^{(r)}$, $g_i(F) = \binom{q - i}{r - i}$; for $F = C_b^{(r, \ell)}$, the gcd vector $(g_0, \dots, g_{r - 1})$ equals $(b,\; 2 \text{ if } p = 0 \text{ else } 1,\; 1, \dots, 1)$). A finite simple $r$-graph $L$ on a designated vertex set $V_L \supseteq \bigcup_{e \in E(L)} e$ (allowing isolated vertices in $V_L$) is \emph{$F$-divisible} if $g_i(F) \mid \deg_L(S)$ for every $0 \le i < r$ and every $i$-set $S \subseteq V_L$. An \emph{$F$-absorber} for $(L, V_L)$ is a finite simple $r$-graph $A$ on $V_A \supseteq V_L$ such that $V_L$ is an independent set in $A$ (no edge of $A$ lies inside $V_L$, so $E(A) \cap E(L) = \emptyset$) and both $A$ and $A \cup L$ admit edge-disjoint decompositions into copies of $F$ (each copy specified by its edge set).

For an $r$-graph $A$ and fixed root set $R \subseteq V(A)$, set (with $\max\emptyset := 0$)
\[
m(A, R) := \max_{\substack{H \subseteq A\\ V(H) \setminus R \neq \emptyset}} \frac{e(H)}{|V(H) \setminus R|},
\qquad
m_r(A, R) := \max\Bigl\{ m(A, R),\; \max_{\substack{H \subseteq A\\ v(H) > r}} \frac{e(H) - 1}{v(H) - r} \Bigr\},
\]
and write $m_r(F) := \max_{H \subseteq F,\, v(H) > r} \frac{e(H) - 1}{v(H) - r}$. Equivalently, $m_r(A, R) \le d$ holds if and only if for every vertex subset $W \subseteq V(A)$:
\begin{align*}
e_A(W) &\;\le\; d\,|W \setminus R| &&\text{(rooted test)},\\
e_A(W) - 1 &\;\le\; d\,(|W| - r) \quad\text{whenever } e_A(W) \ge 1 &&\text{(ordinary test)}.
\end{align*}
A real $d > 0$ is \emph{admissible} for $F$ if for every $k \ge 1$ there exists $N = N(F, d, k)$ such that every $F$-divisible $(L, V_L)$ with $|V_L| \le k$ admits an $F$-absorber $A$ with $|V_A| \le N$ and $m_r(A, V_L) \le d$ (for an empty leave, the empty absorber $A = \emptyset$ on $V_A = V_L$ satisfies both tests vacuously). Define $\dabsr{r}(F)$ (written $\dabs(F)$ at $r = 2$) as the infimum of all admissible reals $d > 0$. Whenever $e(F) \ge 2$ and $F$ is not a matching, a matching of $e(F)$ disjoint edges is $F$-free and forces any absorber to contain a copy of $F$, so every admissible $d$ satisfies $d \ge m_r(F)$.
\end{definition}

\begin{definition}[Rooted Degeneracy Threshold]\label{def:rooted-deg}
For an $r$-graph $A$ and root set $R \subseteq V(A)$, the \emph{rooted degeneracy} of $(A, R)$ is the least integer $d$ for which the nonroots $V(A) \setminus R$ can be ordered $v_1, \dots, v_u$ so that each $v_i$ lies in at most $d$ edges of $A$ contained in $R \cup \{v_1, \dots, v_i\}$. Let $\Ddeg(K_q^{(r)})$ be the least integer $d$ such that every finite $K_q^{(r)}$-divisible $r$-graph $L$ admits a $K_q^{(r)}$-absorber $A$ (with $V(L)$ independent) of rooted degeneracy at most $d$.
\end{definition}

\begin{remark}[Concatenation and First-Layer Rule]\label{rem:concat}
Delcourt--Kelly--Postle~\cite[Lemma~5.1]{DKP2024} extends verbatim to every uniformity $r \ge 2$: if $G_1$ satisfies both rooted and ordinary $r$-density bounds at $d > 0$ relative to $R$, and an edge-disjoint $G_2$ satisfies both bounds at $d$ relative to $R \cup V(G_1)$, then $G_1 \cup G_2$ satisfies both bounds at $d$ relative to $R$. Specifically, for the ordinary test on any subset $W$ containing at least one selected edge, start with the \emph{first} layer containing a whole selected edge in $W$, restrict that count to vertices of that layer (where $e - 1 \le d(v - r)$ holds, with equality on a single $r$-edge at $v = r$), and charge each subsequent layer only for vertices of $W$ newly introduced by that layer via its rooted bound.
\end{remark}

\subsection{Ridge-Connected Closed Trades, Amplification, and Doubling}

\begin{definition}[Simple Closed Clique Trades and Ridge-Connectivity]\label{def:trade}
Let $q > r \ge 2$. A \emph{simple closed $K_q^{(r)}$-trade} (or \emph{strength-$r$ Steiner trade} of block size $q$) is a pair $(\calT_1, \calT_2)$ of nonempty disjoint families of $q$-subsets (\emph{blocks}) of a finite vertex set $V$ whose $r$-shadows coincide with multiplicity~$1$ on every $r$-edge (\emph{ridge}):
\[
E \;=\; \bigsqcup_{Q \in \calT_1} \binom{Q}{r} \;=\; \bigsqcup_{Q \in \calT_2} \binom{Q}{r},
\qquad V = \bigcup_{e \in E} e.
\]
Its \emph{volume} is $|\calT_1| = |\calT_2|$ (blocks per sign). The \emph{dual graph} on $\calT_1 \sqcup \calT_2$ joins $Q_1 \in \calT_1$ to $Q_2 \in \calT_2$ whenever $|Q_1 \cap Q_2| \ge r$. A trade is \emph{ridge-connected} (\emph{edge-connected} at $r = 2$) if its dual graph is connected, which is equivalent to minimality (no proper nonempty closed subtrade), and for $q = r + 1$ makes it a minimal mod-$2$ $r$-cycle.
\end{definition}

\begin{remark}[Necessity of Ridge-Connectivity]\label{rem:ridge-conn}
Vertex-shadow connectivity does not suffice for $r \ge 3$: gluing two $4$-dimensional cross-polytope $K_4^{(3)}$-trades at a single vertex yields a simple $4$-partite vertex-connected trade with $v = 15, e = 64$, violating $e \ge 6v - 20 = 70$ and $e \ge 7v - 24 = 81$, because its dual graph has two components.
\end{remark}

\begin{lemma}[Facet-Sum Amplification for Simplex Trades]\label{lem:amplification}
Fix $r \ge 2$ and $s > 0$. If there exists a constant $C$ such that every nonempty ridge-connected simple closed $K_{r + 1}^{(r)}$-trade satisfies $e \ge sv - C$, then every such trade satisfies $e \ge s(v - r - 1) + (r + 1)$.
\end{lemma}

\begin{proof}
Join $m \ge 2$ disjoint copies of $G$ in a chain by identifying one block $b_1$ of copy $i$ with one opposite-sign block $b_2$ of copy $i + 1$ and deleting both matched blocks. Simplicity is preserved, and the $(r + 1)$-regular bipartite dual graph stays connected upon deleting one vertex (any putative component with $a$ blocks on $b$'s side and $c$ on the opposite side receives $(r + 1)(c - a)$ edges from $b$, forcing a single component). The resulting ridge-connected trade has $v_m = mv - (m - 1)(r + 1)$ vertices and $e_m = me - (m - 1)(r + 1)$ ridges. Applying $e_m \ge sv_m - C$, dividing by $m$, and letting $m \to \infty$ yields the claim.
\end{proof}

\begin{theorem}[Unified Doubling Reduction and Endpoint Inadmissibility]\label{thm:doubling}
Fix $q > r \ge 2$. Suppose every ridge-connected simple closed $K_q^{(r)}$-trade in a class closed under doubling across an independent root set satisfies $e(G) \ge s \cdot v(G) - C$, and let $L$ be any nonempty $K_q^{(r)}$-free $K_q^{(r)}$-divisible $r$-graph on $V_L$ with no proper nonempty $K_q^{(r)}$-divisible subleave. Then every $K_q^{(r)}$-absorber $A$ for $L$ (in that class) contains an active sub-$r$-graph $H \subseteq A$ with $U := V(H) \setminus V_L \neq \emptyset$ satisfying
\begin{equation}\label{eq:doubling-general}
\frac{e(H)}{|U|} \;\ge\; s + \frac{s|V_L| - C - e(L)}{2|U|}.
\end{equation}
Whenever $s|V_L| - C - e(L) > 0$, every admissible density exceeds $s$, $\dabsr{r}(K_q^{(r)}) \ge s$, and no finite absorber attains $m_r(A, V_L) \le s$ on $L$.

For $q = r + 1$, the \emph{stacked-sphere leave} $\nabla K_{r + 1}^{(r)}$ (formed from an $(r + 1)$-set $Q$ by attaching a fresh vertex $x_f$ to each $r$-face $f \subset Q$ and retaining all $r$-faces of $f \cup \{x_f\}$ other than $f$) is a $K_{r + 1}^{(r)}$-free balanced $(r + 1)$-partite $r$-graph on $|V_L| = 2(r + 1)$ vertices and $e(L) = r(r + 1)$ edges with no proper nonempty $K_{r + 1}^{(r)}$-divisible subleave. Substituting $C = (r + 1)(s - 1)$ from Lemma~\ref{lem:amplification} into~\eqref{eq:doubling-general} gives
\begin{equation}\label{eq:doubling-simplex}
\frac{e(H)}{|U|} \;\ge\; s + \frac{(r + 1)(s + 1 - r)}{2|U|}.
\end{equation}
\end{theorem}

\begin{proof}
Cancel $\calB_1 \cap \calB_2$ from the decompositions of $A$ and $A \cup L$, and take the dual components of $\calT_1 \cup \calT_2$ across shared absorber edges. Each component's share of $L$ is $K_q^{(r)}$-divisible by subtracting block sums, so a unique component carries all of $L$, with absorber edges $H \subseteq A$ and nonroots $U := V(H) \setminus V_L \neq \emptyset$ (by root independence and $K_q^{(r)}$-freeness). Doubling this component across $V_L$ and swapping signs on the second copy produces a simple ridge-connected closed $K_q^{(r)}$-trade on $2|U| + |V_L|$ vertices and $2e(H) + e(L)$ ridges, yielding~\eqref{eq:doubling-general}. For $\nabla K_{r + 1}^{(r)}$, its indicator equals $\sum_{f \subset Q}\mathbf{1}_{f \cup \{x_f\}} - \mathbf{1}_Q$, proving divisibility and $(r + 1)$-partite balance (assigning $x_f$ colour $Q \setminus f$); no $(r + 1)$-clique exists since no edge joins two fresh vertices and every base ridge $f \subset Q$ is absent; and every $(r - 1)$-face lies in two edges forming a connected mod-$2$ cycle, forcing indivisibility.
\end{proof}

\subsection{The Bidirectional Hinge-Chain Transfer Lemma}

\begin{lemma}[Bidirectional Hinge-Chain Transfer Lemma]\label{lem:hinge-chain}
Let $q > r \ge 2$ and $D > 0$. Suppose $(\calT_1, \calT_2)$ is a simple closed $K_q^{(r)}$-trade with shadow $E_T$ containing opposite blocks $P \in \calT_1$ and $P' \in \calT_2$ with $P \cap P' = f$ ($|f| = r$), such that deleting $\binom{P}{r}$ (resp.\ $\binom{P'}{r}$) yields a \emph{booster} $E_T \setminus \binom{P}{r}$ (resp.\ $E_T \setminus \binom{P'}{r}$) satisfying both rooted and ordinary $r$-density bounds at $D$ relative to $P$ (resp.\ $P'$).

Then for any two prescribed $q$-blocks $S_0, S_m$ sharing exactly $f$ and every integer $m \ge 2$, there exists a simple $r$-graph $H$ with $S_0 \cup S_m$ independent in $H$ such that:
\begin{enumerate}[label=(\arabic*),nosep]
\item $H \cup \bigl(\binom{S_0}{r} \setminus \{f\}\bigr)$ and $H \cup \bigl(\binom{S_m}{r} \setminus \{f\}\bigr)$ both admit $K_q^{(r)}$-decompositions;
\item $m_r(H, S_0 \cup S_m) \le D + \frac{2(r + 1)D(q - r)}{m}$;
\item when $q = r + 1$ and $D \ge r$, setting $\delta := D - r \ge 0$, we have $m_r(H, S_0 \cup S_m) \le D + \frac{\delta}{m - 1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Introduce $m - 1$ intermediate $q$-blocks $S_1, \dots, S_{m - 1}$ sharing $f$ and otherwise pairwise disjoint and disjoint from $S_0 \cup S_m$. For $i = 1, \dots, m$, place a fresh copy $(\calT_1^{(i)}, \calT_2^{(i)})$ identifying $(P, P')$ with $(S_{i - 1}, S_i)$, omit $S_{i - 1}$ from $\calT_1^{(i)}$ and $S_i$ from $\calT_2^{(i)}$, let $H_i$ be copy $i$'s edges outside $\binom{S_{i - 1}}{r} \cup \binom{S_i}{r}$, and put $H := \bigl(\bigcup_{i = 1}^m H_i\bigr) \cup \bigl(\bigcup_{i = 1}^{m - 1}(\binom{S_i}{r} \setminus \{f\})\bigr)$. Since $m \ge 2$, every edge of $H$ contains a fresh vertex outside $S_0 \cup S_m$, and choosing $\calT_2^{(i)} \setminus \{S_i\}$ vs.\ $\calT_1^{(i)} \setminus \{S_{i - 1}\}$ proves~(1).

For~(2), fix $W \subseteq V(H)$, set $u := |W \setminus (S_0 \cup S_m)|$, and for each $j \in \{1, \dots, m\}$ define $\Lambda_j(W) := \max\bigl(0,\; e_{H_j}(W) - D|W \cap (V(H_j) \setminus (S_{j - 1} \cup S_j))|\bigr)$. Ordering steps inward from both ends toward step $j$ adds directional booster layers (each at $D$) and finally $H_j$ alone (satisfying the ordinary bound at $D$). Including $S_j \setminus f$ relative to $S_{j - 1}$ gives $\Lambda_j(W) \le D(q - r)$, while $\Lambda_j(W) = 0$ if $W$ meets no fresh vertex of $V(H_j) \setminus (S_0 \cup S_m)$. Since each nonroot lies in at most two steps, some $j$ has $\Lambda_j(W) \le \frac{2D(q - r)u}{m}$. Applying Remark~\ref{rem:concat} yields the rooted bound $D + \frac{2D(q - r)}{m}$ and, via $u \le |W| \le (r + 1)(|W| - r)$ for $|W| > r$, the ordinary bound $D + \frac{2(r + 1)D(q - r)}{m}$.

For~(3) ($q = r + 1$), assign each edge of $H$ to its first copy. If $W$ misses $S_i \setminus f$ for some $1 \le i \le m - 1$, splitting into left ($1 \dots i$) and right ($i + 1 \dots m$) segments yields zero excess; otherwise $u \ge m - 1$, copies $1 \dots m - 1$ have zero excess, and copy $m$ (including $S_m \setminus f$ and deducting the $r$ absent edges of $\binom{S_m}{r} \setminus \{f\}$) has excess at most $D - r = \delta$, giving $m_r(H, S_0 \cup S_m) \le D + \frac{\delta}{m - 1}$.
\end{proof}

\section{Universal Pendant-Edge Dichotomy}\label{sec:pendant}

This section proves Theorem~\ref{thm:main-pendant} (formalized end-to-end in Lean~4.37.0 in \nolinkurl{PendantEdgeDichotomy.lean}; see Section~\ref{sec:verification}).

\begin{proof}[Proof of Theorem~\ref{thm:main-pendant}]
Let $F$ be an $r$-graph ($r \ge 2$) with no isolated vertices, $b := e(F) \ge 2$, and a pendant edge $p \in E(F)$ containing exactly one vertex $w$ of degree $> 1$ in $F$. For every $1 \le i \le r - 1$, any $i$-subset of $p \setminus \{w\}$ lies in exactly one edge of $F$, so $g_i(F) = 1$ for all $1 \le i < r$, and $(L, V_L)$ is $F$-divisible if and only if $b \mid e(L)$. Since $p$ meets another edge of $F$ at $w$, those two edges span at most $2r - 1$ vertices, so $m := m_r(F) \ge \frac{1}{r - 1}$. A matching of $b$ disjoint edges is $F$-divisible and $F$-free, forcing $d \ge m$ for every admissible $d$.

\smallskip
\noindent\textbf{Upper construction and exact attainment when $m > \frac{1}{r - 1}$.}
Set $D := m$ if $m > \frac{1}{r - 1}$, and $D := m + \varepsilon$ ($\varepsilon > 0$) if $m = \frac{1}{r - 1}$. Choose an integer interior path length
\[
n \;:=\; k - 1 \;\ge\; \max\left\{2,\; \left\lceil \frac{D}{D(r - 1) - 1} \right\rceil\right\}.
\]
Let $Q$ be the $r$-graph obtained from $F - p$ by deleting the $r - 1$ isolated vertices $p \setminus \{w\}$ (retaining all other components of $F$ if $F$ is disconnected). For an empty leave take $A = \emptyset$; otherwise partition $E(L)$ into groups of $b$ edges $\{f_1, \dots, f_b\}$. For each group independently:
\begin{enumerate}[label=(\roman*),nosep]
\item Introduce a fresh copy $F^*$ of $F$ with edges $g_1, \dots, g_b$.
\item For each $j = 1, \dots, b$, pick one vertex $a_j \in f_j$ and one vertex $b_j \in g_j$, and build a loose path of $k + 1$ edges $e_0 = f_j, e_1, \dots, e_{k - 1}, e_k = g_j$ where consecutive edges $e_i, e_{i + 1}$ share a single distinct port vertex $w_i$ ($w_0 = a_j$, $w_{k - 1} = b_j$) and all other vertices of $e_1, \dots, e_{k - 1}$ are completely private. Because $n = k - 1 \ge 2$, every interior edge contains fresh vertices and at most one old endpoint ($a_j$ or $b_j$), consecutive edges are distinct, and nonconsecutive edges are disjoint within each path.
\item At each port $w_i$ ($0 \le i \le k - 1$), attach a private copy $Q_i$ of $Q$ identifying $w \in V(Q)$ with $w_i$ (so $Q_i \cap e_i = Q_i \cap e_{i + 1} = \{w_i\}$).
\end{enumerate}
Let $A$ be the union of all $F^*$, all interior path edges $e_1, \dots, e_{k - 1}$, and all $Q_i$. Every edge of $A$ uses a fresh vertex outside $V_L$, so $V_L$ is independent in $A$, and both $Q_i \cup \{e_i\}$ and $Q_i \cup \{e_{i + 1}\}$ are copies of $F$. With $L$, take $Q_i \cup \{e_i\}$ ($0 \le i \le k - 1$) together with $F^*$; without $L$, take $Q_i \cup \{e_{i + 1}\}$ ($0 \le i \le k - 1$), which consumes $F^*$.

To verify $m_r(A, V_L) \le D$, order the layers as all terminal copies $F^*$ (one by one), then all interior paths $\{e_1, \dots, e_{k - 1}\}$ (one by one), then all attached copies $Q_i$ (one by one), always rooting at $V_L$ plus all earlier layers:
\begin{enumerate}[label=(\arabic*),nosep]
\item \emph{Each terminal copy $F^*$:} disjoint from earlier layers, so it inherits the ordinary bound at $m \le D$. On any nonempty selection of $h \ge 1$ edges of $F^*$ spanning $v$ non-isolated vertices, $v \le rh$; for $h = 1$, $\frac{1}{r} < \frac{1}{r - 1} \le D$, and for $h \ge 2$, $\frac{h}{v} \le \frac{h - 1}{v - r} \le m \le D$.
\item \emph{Each interior path of $n$ edges:} only $a_j, b_j$ are old. Any selection of $h \ge 1$ edges forming $c \ge 1$ contiguous runs spans $v = h(r - 1) + c$ vertices. If $h < n$, then $a_j$ and $b_j$ cannot lie in the same run, so at most $c$ vertices of the selection are old, leaving $u \ge h(r - 1)$ fresh vertices and $\frac{h}{u} \le \frac{1}{r - 1} \le D$. If $h = n$, then $c = 1$ and $u \ge n(r - 1) - 1$, giving $n \le D(n(r - 1) - 1)$ by our choice of $n$. For the ordinary test, $v - r = (h - 1)(r - 1) + c - 1 \ge (h - 1)(r - 1)$, giving $h - 1 \le \frac{1}{r - 1}(v - r) \le D(v - r)$.
\item \emph{Each attached copy $Q_i$:} meets the past solely at $w_i$ and inherits the ordinary bound at $m \le D$. For any $h \ge 1$ selected edges of $Q_i$ using $u$ vertices outside $\{w_i\}$, adding $w_i$ (if absent) and the pendant edge $p$ (with its $r - 1$ tips) produces a subgraph $H \subseteq F$ on $u + r$ vertices with $h + 1$ edges (even if the selection lies in another component of $F$); hence $\frac{h}{u} = \frac{e(H) - 1}{v(H) - r} \le m \le D$.
\end{enumerate}
By Remark~\ref{rem:concat}, $m_r(A, V_L) \le D$ with uniformly bounded vertex count $O_{F, n}(e(L)) = O_{F, n}(|V_L|^r)$. Taking $D = m$ when $m > \frac{1}{r - 1}$ proves exact attainment; letting $\varepsilon \to 0$ when $m = \frac{1}{r - 1}$ proves $\dabsr{r}(F) = \frac{1}{r - 1}$.

\smallskip
\noindent\textbf{Non-attainment for linear $r$-uniform hypertrees.}
Every nonempty subhypergraph of a linear $r$-uniform hypertree is a linear forest and hence satisfies $v \ge (r - 1)e + 1$, giving $m_r(F) = \frac{1}{r - 1}$. On a matching leave $L$ of $b = e(F) \ge 2$ disjoint edges, cancel identical copies from both decompositions of any $F$-absorber $A$ and take an active block-edge component meeting $L$; subtracting block counts shows $b \mid e(L')$, forcing $L' = L$. Since $F$ is connected, the bipartite vertex--edge incidence graph of $H \cup L$ (absorber edges $H \subseteq A$, nonroots $U := V(H) \setminus V_L$) is connected on $|U| + rb + e(H) + b$ nodes and $r(e(H) + b)$ incidences; hence $|U| \le (r - 1)e(H) - b + 1 < (r - 1)e(H)$, so $\frac{e(H)}{|U|} > \frac{1}{r - 1}$.
\end{proof}

\section{Exact Cycle and Overlap-Cycle Absorber Thresholds}\label{sec:cycles}

This section proves all three parts of Theorem~\ref{thm:main-cycles}. Subsection~\ref{subsec:graph-cycles} establishes the graph cycle threshold $C_b$ ($r = 2, b \ge 3$, formalized in Lean~4.37.0 in \nolinkurl{CycleDensityBarrier.lean}). Subsections~\ref{subsec:walk-lemma}--\ref{subsec:boundary-sep} develop the general $r$-uniform overlap-cycle theory ($C_b^{(r, \ell)}$ for $1 \le \ell \le r/2, b \ge 3$; paper proofs, incorporating all referee refinements).

\subsection{Graph Cycles \texorpdfstring{$C_b$ ($b \ge 3$)}{Cb (b >= 3)}}\label{subsec:graph-cycles}

\begin{proof}[Proof of Theorem~\ref{thm:main-cycles}(1)]
Set $D := \frac{b}{b - 2}$.

\smallskip
\noindent\textbf{Lower bound and order obstruction (all $b \ge 3$).}
Let $L = C_m$ ($m = kb$, $k \ge 2$). Cancel common $b$-cycles from both decompositions of any $C_b$-absorber $A$ for $L$, and take a cycle-edge adjacency component meeting $E(L)$; its active leave edges have even degree at every vertex, so it carries all of $L$. Let $H \subseteq A$ be its absorber edges ($e := e(H)$) and $U := V(H) \setminus V_L$ ($u := |U| > 0$). Over $\F_2$, the edge-by-cycle incidence matrix of the $(2e + m)/b$ active $b$-cycles on $H \cup L$ has trivial kernel (each leave edge lies in one active cycle, pinning its coefficient to $0$ and propagating $0$ across the component). Since every column lies in the binary cycle space of the connected graph $H \cup L$ (dimension $(e + m) - (u + m) + 1 = e - u + 1$),
\begin{equation}\label{eq:cycle-lower}
\frac{2e + m}{b} \;\le\; e - u + 1,
\qquad\text{hence}\qquad
e \;\ge\; Du + \frac{m - b}{b - 2} \;>\; Du.
\end{equation}
Thus every admissible density exceeds $D$, no finite absorber attains $D$ on $C_m$, and $m_2(A, V_L) \le D + \varepsilon$ ($0 < \varepsilon \le 1$) forces $u = \Omega_b(m/\varepsilon)$ (and $u = \Omega_b(m)$ by edge counting).

\smallskip
\noindent\textbf{Upper bound for $b = 3$ and planar construction for all $b \ge 3$.}
For $b = 3$, $C_3 = K_3$ has $\dabs(K_3) \le 3$~\cite[Theorem~1.14]{DKP2024} (and also follows from Theorem~\ref{thm:overlap-upper} / Section~\ref{subsec:boundary-sep} below). More generally, for every $b \ge 3$, subdividing the three equators of the octahedron into paths of lengths $l_1 + l_2 + l_3 = b$ with $b/4 \le l_i \le b/2$ (for $b \neq 5$; at $b = 5$, assign length $1$ to the four edges dual to two parallel top edges and two perpendicular bottom edges of the dual cube, and length $2$ to the remaining $8$ edges) yields a face-$2$-coloured planar graph of girth $b$ whose faces are all $b$-gons. Gluing two copies along a rotated $b$-face (for $b \ge 4$) creates opposite faces meeting in a single edge while preserving girth $b$, giving a planar unit gadget with $e \le D(v - 2)$ on every subgraph; flipping each edge of an initial absorber~\cite[Lemma~8.8]{BKLO2016} via length-$m$ chains of these gadgets gives $m_2 \le D + \frac{1}{m - 1}$.

\smallskip
\noindent\textbf{Linear-order Euler-tour transformer ($b \ge 4$).}
To attain optimal linear order $O_b(m(1 + 1/\varepsilon))$ for $b \ge 4$, take a nonempty $C_b$-divisible $m$-edge leave $L$, and form $Z$ by attaching two $b$-cycles per nonempty component (joining a component representative to a private junction and that junction to one common fresh vertex at distance $\lfloor b/2 \rfloor$ in each cycle). Then $L \cup Z$ has a connected even edge support with an Euler tour $X_0$ of length $M$ divisible by $b$ satisfying $2b \le M \le (1 + 2b)m$. Applying the tour-transformer assembly of Subsections~\ref{subsec:overlap-upper}--\ref{subsec:boundary-sep} at $r = 2, \ell = 1, p = 0$ with $t = \lceil \frac{3}{(b - 2)\varepsilon} \rceil + 1$ fresh intermediate $M$-cycles produces a $C_b$-absorber with $m_2(A, V_L) \le D + \frac{3}{(b - 2)t} \le D + \varepsilon$ and at most $2bm + tM(2b - 4) = O_b(m(1 + 1/\varepsilon))$ nonroot vertices.
\end{proof}

\subsection{The Closed-Walk Lemma and Connected Overlap-Cycle Trades}\label{subsec:walk-lemma}

We now turn to general $r$-uniform overlap cycles $C_b^{(r, \ell)}$ ($r \ge 2$, $1 \le \ell \le r/2$, $b \ge 3$, $p := r - 2\ell$). All multigraphs in Lemma~\ref{lem:closed-walks} are finite and \emph{loopless} (parallel edges are allowed and remain distinct by index). A \emph{closed walk} is a cyclic sequence of positive length ($\ge 1$) considered up to cyclic shift and reversal; it is \emph{non-backtracking} if it never leaves a vertex along the same edge-end through which it arrived. Repetitions of walks are allowed in a family $\calW$.

\begin{lemma}[Closed-Walk Bound on Bridgeless Subcubic Multigraphs]\label{lem:closed-walks}
Let $G$ be a finite connected bridgeless loopless multigraph in which every vertex has degree $2$ or $3$, and let $\ell \ge 1$ be an integer. Let $\calW$ be a finite multiset of positive-length non-backtracking closed walks in $G$ which together traverse every edge of $G$ exactly $2\ell$ times (both directions counted). Then
\begin{equation}\label{eq:walk-bound}
|\calW| \;\le\; \ell\bigl(e(G) - v(G) + 2\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Induct on $e(G) - v(G) \ge 0$.

\smallskip
\noindent\emph{Base case ($e(G) = v(G)$).} Then $G$ is a cycle (including a digon of two parallel edges). Because every walk in $\calW$ has positive length and is non-backtracking, it winds around the cycle at least once and therefore traverses any fixed edge at least once. Thus $|\calW| \le 2\ell = \ell(e(G) - v(G) + 2)$.

\smallskip
\noindent\emph{Inductive step ($e(G) > v(G)$).} We construct an open ear decomposition directly without assuming simple $2$-connectivity: start with any cycle $G_0 \subseteq G$ (allowing a digon). As long as $G_k \neq G$, every component $C$ of $G - V(G_k)$ has at least two edge-attachments to $G_k$ (since $G$ is bridgeless) and at least two \emph{distinct} attachment vertices in $G_k$ (a single attachment vertex $w \in V(G_k)$ would have degree $\le 3$, leaving at most one edge from $w$ to $V(G_k) \setminus \{w\}$, which would be a bridge of $G$). Thus we may adjoin an open path through $C$ between two distinct vertices of $G_k$; once all vertices are covered, adjoin each remaining chord as a single-edge ear (covering triple parallel edges as well). Every prefix stays connected, bridgeless, and loopless, with all degrees $2$ or $3$.

Let $f$ be the last ear of this decomposition: a path of length $\ge 1$ with distinct degree-$3$ endpoints $u, u'$ and interior vertices of degree~$2$, such that $G' := G - E(f) - V_{\mathrm{int}}(f)$ is connected, bridgeless, loopless, and has all degrees $2$ or $3$, with $e(G') - v(G') = e(G) - v(G) - 1$.

At $u$, let the other two edge-ends be $a, a'$, and write $x_{aa'}, x_{af}, x_{a'f}$ for the total passage counts between pairs of edge-ends across $\calW$. Because every edge is traversed $2\ell$ times and walks are non-backtracking,
\[
x_{aa'} + x_{af} \;=\; x_{aa'} + x_{a'f} \;=\; x_{af} + x_{a'f} \;=\; 2\ell,
\]
which solves uniquely to $x_{aa'} = x_{af} = x_{a'f} = \ell$. Symmetrically at $u'$ (with other edge-ends $c, c'$), $x_{cc'} = x_{cf} = x_{c'f} = \ell$. Every walk entering $f$ traverses $f$ in full ($2\ell$ traversals total). Orient all $2\ell$ ear traversals from $u$ to $u'$ for classification only: if $s$ traversals enter via $a$ and exit via $c$, the endpoint totals $\ell$ force the $2 \times 2$ crossing-type table
\[
\#(a \to c) = s, \qquad
\#(a \to c') = \ell - s, \qquad
\#(a' \to c) = \ell - s, \qquad
\#(a' \to c') = s.
\]
Pair the $s$ crossings of type $ac$ bijectively with the $s$ crossings of type $a'c'$, and pair the $\ell - s$ crossings of type $ac'$ bijectively with the $\ell - s$ crossings of type $a'c$ (this is integral for all $\ell \ge 1$ and all $0 \le s \le \ell$).

Perform the following surgery sequentially on each of the $\ell$ pairs: excise both crossings of $f$ from the family and rejoin the four loose ends as $a$--$a'$ at $u$ and $c$--$c'$ at $u'$. If the two excised crossings lie in two distinct walks, those two walks merge into one positive-length closed walk (losing $1$ walk). If they lie in the same walk, successive crossings of $f$ are separated by nonempty segments outside $f$ (since $f$ cannot be reversed immediately), so cutting both crossings leaves two nonempty complementary segments, and rejoining distinct ends $a$--$a'$ and $c$--$c'$ yields either one or two positive-length closed walks (losing at most $1$ walk). No other edge traversal is altered, and parallel edges remain distinct by index. Thus the resulting family $\calW'$ of positive-length non-backtracking closed walks covers every edge of $G'$ exactly $2\ell$ times and satisfies $|\calW'| \ge |\calW| - \ell$. By induction, $|\calW| \le |\calW'| + \ell \le \ell(e(G') - v(G') + 2) + \ell = \ell(e(G) - v(G) + 2)$.
\end{proof}

\begin{remark}[Surface Topology, Non-Layering, and Necessity of Bridgelessness]\label{rem:walk-remarks}
At $\ell = 1$, gluing disks to the walks gives a closed surface whose vertex links are digons or triangles, so~\eqref{eq:walk-bound} is Euler's inequality. For $\ell \ge 2$, Lemma~\ref{lem:closed-walks} does \emph{not} follow by decomposing $\calW$ into $\ell$ layers of multiplicity~$2$: on $K_{3,3}$ (girth~$4$), any $\ell = 1$ family has at most $4$ walks (by nonplanarity, or $2e/4 = 9/2$), whereas at $\ell = 2$ the nine $4$-cycles cover every edge four times, achieving $9 > 2 \cdot 4$ (and still $\le 2(9 - 6 + 2) = 10$). The bridgeless hypothesis is also necessary: subdivide one edge $ab$ of each of three copies of $K_4$ (on $a, b, c, d$) at $w$ and join the three $w$'s to a common centre $0$ ($v = 16, e = 24$, so $e - v + 2 = 10$). At $\ell = 2$, taking twice each of $acd, bcd, awbc$ in each blob plus one excursion $0, w, a, d, b, w, 0, z, \dots$ for each of the three pairs of blobs produces $21$ non-backtracking closed walks covering every edge four times, exceeding $2 \cdot 10 = 20$ (in fact $21/2 = 10.5$ is the exact supremum of $|\calW|/\ell$ on this graph).
\end{remark}

A \emph{closed $C_b^{(r, \ell)}$-trade} is a finite indexed family $T$ of $r$-edges on a vertex set $V(T) = \bigcup_{E \in T} E$ equipped with two partitions $\calP, \calN$ of the index set of $T$ into blocks, each block realizing a copy of $C_b^{(r, \ell)}$ (injective on the vertices of that block). Its \emph{block graph} $B$ is the $b$-regular bipartite multigraph on $\calP \sqcup \calN$ with one edge per indexed $E \in T$ joining its positive and negative blocks.

\begin{theorem}[Sharp Connected Overlap-Cycle Trade Bound]\label{thm:overlap-trade}
Fix $r \ge 2$, $1 \le \ell \le r/2$, $b \ge 3$, and $D := D(r, \ell, b) = \frac{b}{b(r - \ell) - 2\ell}$. For every closed $C_b^{(r, \ell)}$-trade $T$ with $e = |T|$ indexed edges, $v = |V(T)|$ used vertices, and $c$ connected components in its block graph $B$,
\begin{equation}\label{eq:overlap-trade}
v \;\le\; \frac{e}{D} + 2\ell c \;=\; (r - \ell)e - \frac{2\ell}{b}e + 2\ell c.
\end{equation}
In particular, when $B$ is connected ($c = 1$), $b(v - 2\ell) \le [b(r - \ell) - 2\ell]e$, and this bound is sharp for every $(r, \ell, b)$.
\end{theorem}

\begin{proof}
Summing componentwise reduces~\eqref{eq:overlap-trade} immediately to the connected case $c = 1$ (note that disconnected trades can indeed exceed the single-component intercept, e.g.\ two vertex-disjoint equality trades have $v = e/D + 4\ell$; partial vertex overlaps between components only decrease $v$). Assume henceforth that $B$ is connected.

First, $B$ is bridgeless: deleting a putative bridge splits $\calP \sqcup \calN$ into two sides; a side with $x$ positive and $y$ negative blocks would give $bx - by = \pm 1$, impossible since $b \ge 3$. Form the cubic graph $G$ on $2e$ vertices $\{E^+, E^- : E \in T\}$ and $3e$ edges by adding a \emph{link} $E^+ E^-$ for each $E \in T$, together with the $b$-cycle $E_1^+ \cdots E_b^+$ for each positive block (in cyclic edge order) and $E_1^- \cdots E_b^-$ for each negative block. Since $B$ is connected and bridgeless, $G$ is connected, bridgeless, loopless, and cubic with $e(G) - v(G) = e$. Each block-cycle edge corresponds to one hinge ($\ell$ vertices).

Consider the $re$ vertex--edge incidences $(w, E)$ ($w \in E \in T$). For each positive hinge $H = E \cap E'$ and each $w \in H$, draw a positive arc between $(w, E)$ and $(w, E')$; draw negative arcs identically for negative hinges (counting parallel opposite arcs separately). Because the two hinges of $E$ within one block are disjoint, each incidence lies on at most one positive arc and at most one negative arc. There are $\ell e$ arcs of each sign (even at $b = 3$, consecutive edges of a block occur once per hinge). The arc components are therefore isolated incidences, alternating paths, and alternating cycles (including $2$-arc cycles). If $z$ denotes the number of cyclic components, the total number of incidence components is $re - 2\ell e + z$. Every component belongs to a single vertex $w \in V(T)$ (possibly multiple components per vertex), so
\begin{equation}\label{eq:inc-comp}
v \;\le\; (r - 2\ell)e + z.
\end{equation}

At every edge $E \in T$, exactly $2\ell$ incidences carry a positive arc and $2\ell$ carry a negative arc; retaining every doubly incident $(w, E)$, ignoring isolated incidences completely, and pairing the positive-only incidences at $E$ bijectively with the negative-only incidences at $E$ matches $2\ell$ positive ends to negative ends at each $E$. Reading each positive arc as a step on a positive block-cycle, each negative arc as a step on a negative block-cycle, and each paired passage at $E$ as a traversal of the link $E^+ E^-$, every transition alternates between a link and a block-cycle edge, so there is no immediate reversal (including at closure). Every original alternating cycle survives intact, organizing all arcs into $Z \ge z$ positive-length non-backtracking closed walks in $G$ that traverse every link $2\ell$ times and every block-cycle edge $\ell$ times. Adjoining $\ell$ copies of each of the $2e/b$ block-cycles yields a family $\calW$ of $Z + 2\ell e/b$ positive-length non-backtracking closed walks covering every edge of $G$ exactly $2\ell$ times. Lemma~\ref{lem:closed-walks} yields
\[
z + \frac{2\ell}{b}e \;\le\; Z + \frac{2\ell}{b}e \;\le\; \ell(e + 2).
\]
Substituting $z \le \ell(e + 2) - \frac{2\ell}{b}e$ into~\eqref{eq:inc-comp} proves $v \le (r - \ell)e - \frac{2\ell}{b}e + 2\ell$.

\smallskip
\noindent\emph{Sharpness for all $(r, \ell, b)$.} Take a connected graph $C_b$-trade on $(v_g, e_g)$: for $b = 3$, take the octahedron $K_{2,2,2}$ with its two parities of transversal triangles ($(v_g, e_g) = (6, 12)$); for $b \ge 4$, take two vertices joined by four internally disjoint paths $P_1, P_2, P_3, P_4$ of lengths $2, b - 2, 2, b - 2$ respectively, pairing $(P_1 \cup P_2, P_3 \cup P_4)$ against $(P_1 \cup P_4, P_3 \cup P_2)$ ($(v_g, e_g) = (2b - 2, 2b)$). Expanding every graph vertex into a disjoint $\ell$-bundle and padding every edge with $p = r - 2\ell$ private vertices yields a connected simple closed $C_b^{(r, \ell)}$-trade with $v = \ell v_g + p e_g = e_g / D + 2\ell$ in both cases.
\end{proof}

\begin{remark}[Non-Expanded Trades]\label{rem:k33-nonexpanded}
Theorem~\ref{thm:overlap-trade} does not assume consistent hinge splits across signs. For example, at $(r, \ell, b) = (4, 2, 3)$, indexing $9$ edges by pairs $(i, j) \in [3]^2$ and taking $E_{i, j}$ to be the $4$ grid points outside row $i$ and column $j$ gives a simple connected closed $C_3^{(4, 2)}$-trade (rows vs.\ columns) on $v = 9, e = 9$. Because edges can intersect in a single point, it is not an expanded graph trade, and it satisfies~\eqref{eq:overlap-trade} strictly ($9 > 15/2$).
\end{remark}

\subsection{The Hard Leave \texorpdfstring{$C_{2b}^{(r, \ell)}$}{C\_\{2b\}\^{(r,l)}} and Lower Bound}\label{subsec:overlap-lower}

\begin{theorem}[Hard-Leave Obstruction for All $1 \le \ell \le r/2$, $b \ge 3$]\label{thm:overlap-lower}
Fix $r \ge 2$, $1 \le \ell \le r/2$, $b \ge 3$, $p := r - 2\ell$, and $D := D(r, \ell, b)$. Then the doubled overlap cycle $L := C_{2b}^{(r, \ell)}$ is $C_b^{(r, \ell)}$-divisible and $C_b^{(r, \ell)}$-free, and every finite $C_b^{(r, \ell)}$-absorber $A$ for $L$ with independent root set $V(L)$ satisfies $m(A, V(L)) > D$ strictly. Consequently, every admissible density $d$ satisfies $d > D$, and (provided the admissible set is nonempty) $\dabsr{r}(C_b^{(r, \ell)}) \ge D$.
\end{theorem}

\begin{proof}
First verify the motif codegree gcd vector $(g_0, \dots, g_{r - 1})$ of $F := C_b^{(r, \ell)}$:
\[
\bigl(g_0(F),\, g_1(F),\, g_2(F),\, \dots,\, g_{r - 1}(F)\bigr)
\;=\;
\bigl(b,\; 2 \text{ if } p = 0 \text{ else } 1,\; 1, \dots, 1\bigr).
\]
Indeed, $g_0(F) = b$; at level $i = 1$, every hinge vertex has degree~$2$ and every private vertex has degree~$1$ (giving $g_1 = 2$ if $p = 0$ and $g_1 = 1$ if $p \ge 1$); at every level $2 \le i \le r - 1$, picking one vertex from each of the two opposite hinges of a single edge of $F$ and extending inside that edge yields an $i$-set contained in exactly one edge of $F$, forcing $g_i(F) = 1$. On $L = C_{2b}^{(r, \ell)}$, $b \mid 2b$, and when $p = 0$ every vertex of $L$ has degree~$2$; hence $L$ is $F$-divisible. Moreover, $L$ contains no copy of $F$: the edge-intersection graph of $L$ is a chordless $2b$-cycle, which contains no $b$-cycle (including at $b = 3$, since distinct edges of a copy of $C_3^{(r, \ell)}$ intersect pairwise in $\ell \ge 1$ vertices whereas no $3$ edges of $C_6^{(r, \ell)}$ form a triangle).

Let $A$ be any finite $F$-absorber for $L$ with independent root set $V_L := V(L)$ and decompositions $\calP$ of $A \cup L$ and $\calN$ of $A$. In the block graph on $\calP \sqcup \calN$ (where each leave edge is a loose end attached to one positive block), choose a connected component $\calK$ containing at least one leave edge, with $h$ absorber edges, $m' \ge 1$ leave edges, and $u$ vertices outside $V_L$. Counting edges by blocks gives $b \mid h$ and $b \mid h + m'$, so $m' \in \{b, 2b\}$; also $h > 0$ because $L$ is $F$-free.

Double $\calK$ across $V_L$: take two copies $\calK_1, \calK_2$ sharing $V_L$ and completely disjoint outside $V_L$, putting $\calP_1 \cup \calN_2$ on one side and $\calN_1 \cup \calP_2$ on the other. Each of the $m'$ leave edges is covered once on each side and joins the two copies into one connected block graph, producing a connected indexed closed $F$-trade $T$ with $2h + m'$ indexed edges (parallel edges in $T$ are allowed by Theorem~\ref{thm:overlap-trade}) and at least $2u + \rho$ vertices, where $\rho$ is the number of vertices of $V_L$ covered by the $m'$ active leave edges (any additional roots only help). By Theorem~\ref{thm:overlap-trade},
\[
2u + \rho \;\le\; \frac{2h + m'}{D} + 2\ell.
\]
If $m' = 2b$, then $\rho = (r - \ell)m'$. If $m' = b$, any $b$ edges of $C_{2b}^{(r, \ell)}$ form a union of runs along the $2b$-cycle with at most $b - 1$ internal hinges, so $\rho \ge rb - \ell(b - 1) = (r - \ell)m' + \ell$. In both cases, using $1/D = (r - \ell) - 2\ell/b$,
\[
\rho - 2\ell - \frac{m'}{D} \;\ge\; 2\ell\Bigl(\frac{m'}{b} - 1\Bigr) + \ell\,[m' = b] \;\ge\; \ell \;>\; 0.
\]
Hence $2h/D \ge 2u + \ell > 2u$. Root independence and $h > 0$ force $u > 0$; testing the absorber edges of $\calK$ on their support (including roots) gives $m(A, V_L) \ge h/u > D$.
\end{proof}

\begin{remark}[Scope of Non-Attainment]\label{rem:nonattainment-scope}
Theorem~\ref{thm:overlap-lower} rules out $D$ as an admissible density and shows that no finite absorber of the hard leave $C_{2b}^{(r, \ell)}$ attains $D$. It does \emph{not} assert that every individual leave fails to attain $D$ (for example, $L = C_4$ with a second $4$-cycle $A$ meeting $L$ at two opposite vertices has $m_2(A, V(L)) = 2 = D(2, 1, 4)$, and an already decomposable leave permits the empty absorber), nor does strictness at $D$ alone rule out attainment at a strictly larger infimum when $\dabsr{r}(F) > D$.
\end{remark}

\subsection{Sliding Chains, Overlap-Cycle Transformers, and Matching Upper Bound for \texorpdfstring{$1 \le \ell < r/2$}{1 <= l < r/2}}\label{subsec:overlap-upper}

\begin{theorem}[Matching Upper Bound for All $1 \le \ell < r/2$, $b \ge 3$]\label{thm:overlap-upper}
Fix $r \ge 3$, $1 \le \ell < r/2$ (so $p := r - 2\ell \ge 1$), $b \ge 3$, and $D := D(r, \ell, b)$. For every $\varepsilon > 0$, every $C_b^{(r, \ell)}$-divisible leave $(L, V_L)$ admits a $C_b^{(r, \ell)}$-absorber $A$ with independent root set $V_L$, $m_r(A, V_L) \le D + \varepsilon$, and $O_{r, \ell, b}(e(L)/\varepsilon)$ nonroot vertices (uniformly bounded in $|V_L|$). Combined with Theorem~\ref{thm:overlap-lower}, $\dabsr{r}(C_b^{(r, \ell)}) = D$ and $D$ is not admissible.
\end{theorem}

\begin{proof}
Fix the root set $V_L$ before quantifying over test subsets $W$. If $m := |E(L)| = 0$, take the empty absorber $A = \emptyset$ on $V_L$. Assume $m \ge 1$ (so $b \mid m$). Call an $\ell$-set a \emph{bundle}. Arbitrarily split each leave edge $E_j \in E(L)$ ($j \in \Z/m$) as $E_j = X_j \cup P_j \cup Y_j$ into two disjoint bundles $X_j, Y_j$ and a $p$-set $P_j$.

\smallskip
\noindent\textbf{Step 1: Sliding chains and formal endpoint-split density.}
Put $s := \lceil \ell/2 \rceil$ and $K := sb$. For each $j \in \Z/m$, build a fresh sliding chain from $Y_j$ to $X_{j + 1}$: write a formal string $\sigma$ of length $2K + \ell$ whose first $\ell$ entries list $Y_j$, whose last $\ell$ entries list $X_{j + 1}$, and whose interior $2K - \ell$ entries are completely fresh distinct vertices (note $2K - \ell = 2sb - \ell \ge 6s - 2s = 4s > 0$, and the minimum separation between the two end intervals is $2K - \ell + 1 > \ell + 1$, so no window of length $\ell + 2$ meets both ends even when $Y_j \cap X_{j + 1} \neq \emptyset$). For $0 \le i < K$, let the $i$-th copy $C^i$ of $C_b^{(r, \ell)}$ use window $\sigma[2i, 2i + \ell + 2)$ (zero-based): set
\[
H_1^i := \sigma[2i + 1, 2i + 1 + \ell), \qquad
\sigma_{2i} \in Q_1^i, \qquad
\sigma_{2i + \ell + 1} \in Q_b^i,
\]
allocating fresh hinges $H_2^i, \dots, H_b^i$ and fresh remaining private vertices (this uses only $p \ge 1$, and the two distinguished entries $\sigma_{2i}, \sigma_{2i + \ell + 1}$ lie in distinct edges $1$ and $b$). Defining $W_i := \sigma[2i, 2i + \ell)$ ($0 \le i \le K$, so $W_0 = Y_j$ and $W_K = X_{j + 1}$), the first edge of $C^i$ contains $W_i$ (disjoint from $H_2^i$) and the last edge contains $W_{i + 1}$ (disjoint from $H_b^i$). Let $Z$ be the union of all $m$ chains. Every edge of $Z$ contains a fresh hinge $H_2^i, \dots, H_b^i$, so $Z$ is simple, $V_L$ is independent in $Z$, and $Z$ decomposes natively into the $mK$ copies $C^i$.

Reading $E_1$, then the $b$ edges of each cycle of the first chain in order, then $E_2$, and so on, organizes $L \cup Z$ into a cyclic list of $M := m(1 + Kb)$ edges and $M$ bundles $X_0 = (x_i)_{i \in \Z/M}$ with $b \mid M$, $M \ge 2b$, consecutive bundles disjoint ($x_i \cap x_{i + 1} = \emptyset$), and each list edge $e_i$ containing $x_i \cup x_{i + 1}$ (non-adjacent bundles may overlap, and former hinges $H_1^i$ become part of padding/bundles of single list edges; no transformer block below uses two list edges).

We verify that $Z$ passes both rooted and ordinary tests at $D$. Different chains share only roots, so it suffices to check one chain from $Y_j$ to $X_{j + 1}$ on a selection of $k \ge 1$ edges containing $c$ complete cycles. \emph{Before counting}, split any vertex shared between $Y_j$ and $X_{j + 1}$ into two separate formal endpoints (one at the left end $W_0$, one at the right end $W_K$). On the unglued formal chain, every fresh vertex has interval support across consecutive cycles, and any $k_i \ge 1$ selected edges inside $C^i$ contribute at least $(r - \ell)k_i - \ell[k_i = b]$ vertices not in its entry window $W_i$ (counting contiguous runs of selected edges within $C^i$), while the very first used cycle gains an additional $+\ell$ when its entry window is not deducted.
\begin{itemize}[nosep]
\item \emph{Gap case:} Some run of $s = \lceil \ell/2 \rceil$ consecutive cycles contains no selected edge. Because $2s \ge \ell$, the selected cycles strictly before the gap and strictly after the gap are completely disjoint on the formal chain, and neither side touches the opposite formal end. For the rooted test, discard each side's own formal end (surviving endpoint identification even if one side is empty): this leaves at least $(r - \ell)k - \ell c$ fresh vertices, and $c \le k/b$ (hence $c \le 2k/b$) gives $(r - \ell)k - \ell c \ge k/D$. For the ordinary test, keep the $+\ell$ gain on one nonempty side and discard the other side's formal end (again surviving identification): this yields at least $(r - \ell)k + \ell - \ell c$ actual vertices, and $bc \le 2(k - 1)$ holds (as $c = 0$, or $k \ge bc \ge b \ge 3$ gives $2(k - 1) - bc \ge bc - 2 > 0$), yielding $|W| - r \ge (k - 1)/D$.
\item \emph{No-gap case:} Every one of the $b$ disjoint blocks of $s$ cycles contains at least one selected edge, so $N \ge b$ cycles are used and $k \ge N + (b - 1)c$. For the rooted test, removing both formal ends loses at most one further $\ell$ beyond entry deductions, leaving at least $(r - \ell)k - \ell(c + 1)$ fresh vertices; here $b(c + 1) \le 2k$ (since $2k - b(c + 1) \ge 2N + (b - 2)c - b \ge b > 0$). For the ordinary test, identifying the two formal ends loses at most $\ell$ from the first-cycle $+\ell$ gain, leaving at least $(r - \ell)k + \ell - \ell(c + 1)$ actual vertices; here $2(k - 1) - b(c + 1) \ge 2(N + (b - 1)c - 1) - b(c + 1) \ge (b - 2)(c + 1) \ge 0$, proving $b(c + 1) \le 2(k - 1)$ and $|W| - r \ge (k - 1)/D$.
\end{itemize}
This handles odd $\ell$, partial overlap, and complete coincidence $Y_j = X_{j + 1}$.

\smallskip
\noindent\textbf{Step 2: Overlap-cycle transformers and assembly.}
Given two cyclic lists $X = (x_i)_{i \in \Z/M}$ and $Y = (y_i)_{i \in \Z/M}$ of length $M$ ($b \mid M, M \ge 2b$, consecutive bundles disjoint within each list, $X$ and $Y$ vertex-disjoint), build a \emph{transformer} $T(X, Y)$ from a graph template by expanding every newly introduced graph vertex to a fresh disjoint $\ell$-bundle and expanding each new graph edge $uv$ to $u \cup v$ plus $p$ fresh private vertices (treating distinct positions of $X_0$ as separate attachment slots even if their bundles overlap or coincide):
\begin{itemize}[nosep]
\item \emph{$b = 3$:} Add hubs $h_i$ ($i \in \Z/M$), spokes $h_i x_i, h_i x_{i + 1}, h_i y_i, h_i y_{i + 1}$, and the hub ring $h_{i - 1} h_i$. With $X$'s edges use triangles $x_i x_{i + 1} h_i$ and $y_i h_{i - 1} h_i$; with $Y$'s edges interchange $X \leftrightarrow Y$.
\item \emph{$b \ge 4$:} Add hubs $I_i, O_i$ ($i \in \Z/M$) and internally disjoint paths $I_i x_i, I_i y_i$ of length $\alpha := \lfloor(b + 2)/4\rfloor$, $O_i x_i, O_i y_i$ of length $\phi := \lceil b/4 \rceil$, $I_i O_i$ of length $\beta := b - \alpha - \phi$, and $O_i I_{i + 1}$ of length $\gamma := \beta - 1$ (all positive for $b \ge 4$). With $X$'s edges use the $b$-cycles through $x_i x_{i + 1}, O_i, I_{i + 1}$ (length $1 + \phi + \gamma + \alpha = b$) and through $y_i, I_i, O_i$ (length $\alpha + \beta + \phi = b$); with $Y$'s edges interchange $X \leftrightarrow Y$.
\end{itemize}
Every block uses either one genuine list edge plus fresh material attached to its two disjoint bundles, or one old bundle plus fresh material, so every block is a genuine copy of $C_b^{(r, \ell)}$ (note that even at $p = 0$ unit paths have distinct endpoint bundles because no hub has coincident neighbours, the lists are disjoint, and hub-to-hub paths have distinct ends; at $p \ge 1$ fresh padding separates edges as well, and no block combines a padded chain-end edge with another attachment slot containing its old padding vertex).

Choose an integer $t \ge 2$. Introduce fresh simple $M$-cycles $X_1, \dots, X_{t - 1}$ and a fresh bouquet $X_t$ of $M/b$ copies of $C_b^{(r, \ell)}$ sharing a single fresh bundle, listed in order. Place private transformers $T_i := T(X_{i - 1}, X_i)$ ($1 \le i \le t$), and set $A := Z \cup \bigl(\bigcup_{i = 1}^t T_i\bigr) \cup \bigl(\bigcup_{i = 1}^t E(X_i)\bigr)$. With $L$, $T_i$ absorbs $X_{i - 1}$ for every $i$ and $X_t$ decomposes itself; without $L$, $T_i$ absorbs $X_i$ for every $i$ and $Z$ decomposes itself. Every edge of $A$ meets a nonroot, so $V_L$ is independent in $A$.

\smallskip
\noindent\textbf{Step 3: Rooted and ordinary density of the transformers.}
In one transformer layer with $X$ old and $Y$ a fresh simple $M$-cycle (including $E(Y)$), let $S$ be the set of new graph vertices whose entire $\ell$-bundle lies in $W$, let $e$ be the selected edges of the layer, and put $\sigma := b|S| - (b - 2)e$. Counting only new graph bundles and private edge padding gives
\begin{equation}\label{eq:sigma-id}
|W \setminus R| - \frac{e}{D} \;\ge\; \ell|S| + pe - \frac{e}{D} \;=\; \frac{\ell}{b}\,\sigma.
\end{equation}
Thus the rooted test at $D$ follows from $\sigma \ge 0$, and the ordinary test follows from $\sigma + \frac{b}{\ell}|W \cap R| \ge b + 2$ (substituting $r = 2\ell + p$).
\begin{itemize}[nosep]
\item \emph{Rooted directional bound ($\sigma \ge 0$):} For $b = 3$, charge each $x$-arm to its hub, each $y$-arm to its $y$, and each ring or $Y$-cycle edge $\frac{1}{2}$ to each end; every new vertex pays at most $3$. For $b \ge 4$, a partial path uses at most as many edges as selected interior vertices (cost $\le 0$), while a full path of length $j$ has residual cost $b - 2j$. Set $A_* := b - 2\alpha$, $F_* := b - 2\phi$, $B_* := b - 2\beta$, $C_* := b - 2\gamma$; for $b = 4q + \{0, 1, 2, 3\}$ these equal $(2q, 2q, 0, 2)$, $(2q + 1, 2q - 1, 1, 3)$, $(2q, 2q, 2, 4)$, $(2q + 1, 2q + 1, 1, 3)$. Charge arms to hubs except $1$ unit of each $y$-arm moved to its $y$; allocate $d := 0$ of $B_* + C_*$ to $I$ (all to $O$) if $b \equiv 1 \pmod 4$, and $d := (B_* + C_*)/2$ otherwise. Every hub pays $2A_* - 1 + d = 2F_* - 1 + B_* + C_* - d = b$ and every $y$ pays at most $2 + (b - 2) = b$, giving $\sigma \ge 0$.
\item \emph{Both lists old:} Restoring the moved $y$-units costs at most $\kappa$ per selected hub, where $\kappa := 2$ for $b = 3$ and $\kappa := 1$ for $b \ge 4$; hence $\sigma \ge -\kappa \cdot \#\text{hubs}$.
\item \emph{Ordinary directional bound ($e \ge 1$):} Let $U \subseteq W \cap R$ be the union of old bundles wholly contained in $W$. If $|U| \ge 2\ell$, then $\frac{b}{\ell}|U| \ge 2b \ge b + 2$ and the rooted bound suffices. If $0 < |U| < 2\ell$, we need $\sigma \ge 2$, and \emph{no two consecutive $x_i, x_{i + 1}$ can both lie in $W$} because $x_i \cap x_{i + 1} = \emptyset$ (this handles arbitrary overlap among nonconsecutive old bundles!). If $U = \emptyset$, we need $\sigma \ge b + 2$.
  \begin{itemize}[nosep]
  \item At $b = 3$ ($M \ge 6$), let $k$ hubs and $j$ vertices of $Y$ be selected. For $0 < |U| < 2\ell$: $k = 0$ forces $j \ge 1$ (each $y$ saves both arms, $\sigma \ge 2$); $k \ge 1$ saves $1$ missing $x$-spoke per hub plus $1$ ring unit if $k < M$ (or $M \ge 6$ if $k = M$). For $U = \emptyset$ (target $5$): hubs save $2k$; at $k = 0$, $j \ge 2$ gives $\sigma \ge 2j + [j < M] \ge 5$; at $k = 1$, the ring saves $1$, $j = 1$ saves one arm plus one $Y$-cycle unit, and $j \ge 2$ saves at least $2j - 2 \ge 2$ arms (total $\ge 5$); $k = 2$ gives $\ge 5$; $k \ge 3$ gives $\ge 6$.
  \item At $b \ge 4$, repeatedly peel any new graph vertex of selected degree $\le 1$ (each deletion lowers $\sigma$ by at least $2$). If $0 < |U| < 2\ell$ and any vertex peels, $\sigma \ge 2$; if $U = \emptyset$ and all edges disappear, stop right before the last edge disappears (where $\sigma = b + 2$). Otherwise pass to the minimum-degree-$\ge 2$ core, where no partial path survives, and let $g$ vertices of $Y$ be selected. For $0 < |U| < 2\ell$: $0 < g < M$ saves $b - 2 \ge 2$ on the $Y$-cycle; $g = M$ misses some $x_i$ and saves both slots there ($\ge 2$); $g = 0$ requires $\ge 2$ hubs, and either an $O_i, I_{i + 1}$ pair saves $A_* + F_* - 2 \ge 2$ or absent $\gamma$-paths and missing $y$-arms save at least $1$ per hub (including $b = 5$ where $F_* = 1$). For $U = \emptyset$: $g = M$ saves $2M \ge 4b \ge b + 2$; $2 \le g < M$ saves $(b - 2) + 2g \ge b + 2$; $g = 1$ forces both $y$-arms and saves $(b - 2) + A_* + F_* \ge b + 2$; $g = 0$ leaves only the full subdivided hub ring of length $\ge b$, giving $\sigma \ge 2b > b + 2$.
  \end{itemize}
\end{itemize}
Every transformer $T_i$ has a simple cycle $X_i$ or $X_{i - 1}$ on at least one side ($t \ge 2$), so $T_i$ alone (as a subgraph) inherits the ordinary bound at $D$. The bouquet $X_t$ passes both tests at $D$ (count the first used bouquet cycle ordinarily and all others rooted at the shared bundle).

\smallskip
\noindent\textbf{Step 4: Averaging and uniform order bound.}
Given any test subset $W \subseteq V(A)$, choose the transformer $T_i$ containing the fewest selected hubs, say $\eta$ of them. Because hubs in distinct transformers occupy disjoint nonroot bundles, $\eta \le |W \setminus V_L|/(\ell t)$. Apply Remark~\ref{rem:concat} in the $W$-dependent layer order: $Z$; then $T_1 \cup X_1, \dots, T_{i - 1} \cup X_{i - 1}$; then $X_t, T_t \cup X_{t - 1}, \dots, T_{i + 1} \cup X_i$; and $T_i$ last. Every layer except $T_i$ passes both tests at $D$, while $T_i$ passes the ordinary test at $D$ and has rooted excess at most $D\kappa \ell \eta / b \le \frac{D\kappa}{bt}|W \setminus V_L|$. Thus $e_A(W) \le D\bigl(1 + \frac{\kappa}{bt}\bigr)|W \setminus V_L|$, and for the ordinary test ($|W| > r$), $|W| \le (r + 1)(|W| - r)$ gives $e_A(W) - 1 \le D\bigl(1 + \frac{\kappa(r + 1)}{bt}\bigr)(|W| - r)$ (at $|W| = r$, simplicity gives $e_A(W) \le 1$). Choosing
\[
t \;\ge\; \max\left\{2,\; \left\lceil \frac{D\kappa(r + 1)}{b\varepsilon} \right\rceil\right\}
\]
gives $m_r(A, V_L) \le D + \varepsilon$ with $O_{r, \ell, b}(mt)$ nonroot vertices (uniformly bounded since $m \le \binom{|V_L|}{r}$). Letting $\varepsilon \to 0$ completes Theorem~\ref{thm:overlap-upper}.
\end{proof}

\subsection{Exact Boundary Separation at \texorpdfstring{$r = 2\ell$ ($\ell \ge 2$)}{r = 2l (l >= 2)}}\label{subsec:boundary-sep}

\begin{proof}[Proof of Theorem~\ref{thm:main-cycles}(3)]
Fix $\ell \ge 2$, $r = 2\ell$ ($p = 0$), $b \ge 3$, and $D := D(2\ell, \ell, b) = \frac{b}{\ell(b - 2)}$.

\smallskip
\noindent\textbf{(a) Bundled divisible leaves attain infimum $D$.}
Suppose $(L, V_L)$ is a nonempty $C_b^{(2\ell, \ell)}$-divisible leave ($b \mid m := |E(L)|$ explicitly retained) whose edges split as $E = X_E \cup Y_E$ into disjoint $\ell$-sets so that the graph $G_L$ on chosen $\ell$-bundles (ignoring isolates) with edge set $\{X_E Y_E : E \in E(L)\}$ has all degrees even. Distinct leave edges give distinct graph edges of $G_L$. Replace the sliding chains of Theorem~\ref{thm:overlap-upper} as follows: pick one common fresh centre bundle $O$; for each connected component of $G_L$ (say $c_{\mathrm{comp}}$ components), choose a representative bundle $R_j$ and a private junction bundle $J_j$, and attach a two-cycle branch consisting of an expanded $b$-cycle through $R_j$ and $J_j$ (at graph distance $\lfloor b/2 \rfloor$) and a second expanded $b$-cycle through $J_j$ and $O$ (at distance $\lfloor b/2 \rfloor$). Each cycle is simple even at $b = 3$, and the union $L \cup Z$ has a connected even bundle graph with $M = m + 2b\,c_{\mathrm{comp}}$ edges ($b \mid M, M \ge 2b$) and an Euler tour $X_0$ whose consecutive bundles are disjoint (even if nonconsecutive bundles partially overlap).

Because representatives $R_j$ from distinct components may intersect as point sets, treat \emph{each two-cycle branch} with \emph{both} outer bundles $R_j$ and $O$ rooted (even though $O$ is fresh). Within a single branch all bundles are pairwise disjoint expansions of graph vertices. Any selection of $k \ge 1$ edges in a branch with $a \ge 1$ nonempty connected components and $c \in \{0, 1, 2\}$ full cycles uses $k + a - c$ graph vertices: removing both outer endpoints leaves at least $k - c$ graph vertices unless they lie in the same component, in which case it leaves at least $k - c - 1$ graph vertices (multiplying by $\ell$ gives fresh points). When both outer endpoints are connected, the minimum edge counts are $2\lfloor b/2 \rfloor$ ($c = 0$), $b + \lfloor b/2 \rfloor$ ($c = 1$), and $2b$ ($c = 2$), all satisfying $c + 1 \le 2k/b$, so rooted density is at most $D$. For the ordinary test, take the first nonempty branch unrooted (at least $k + 1 - c$ graph vertices, where $bc \le 2(k - 1)$) and all subsequent branches doubly rooted. Applying Steps~2--4 of Theorem~\ref{thm:overlap-upper} unchanged gives $m_r(A, V_L) \le D + \varepsilon$ for every $\varepsilon > 0$. Since the hard leave $C_{2b}^{(2\ell, \ell)}$ of Theorem~\ref{thm:overlap-lower} is bundled, the infimum on the bundled class (and on $C_{2b}^{(2\ell, \ell)}$ specifically) equals $D$ and is not attained on $C_{2b}^{(2\ell, \ell)}$.

\smallskip
\noindent\textbf{(b) Unrestricted counterexample for $\ell \ge 2$, $b > 6\ell$.}
Take the cyclic graph on $\Z/b$ joining $i$ to $i \pm 1, \dots, i \pm \ell \pmod b$ (simple since $b > 6\ell > 2\ell$). Declare its $b\ell$ edges to be the vertices of a $2\ell$-graph $L$, and declare the $b$ stars (one per $i \in \Z/b$) to be the $b$ edges of $L$. Then every edge of $L$ has size $2\ell$, every vertex of $L$ has degree~$2$, and distinct edges of $L$ intersect in at most~$1$ vertex. Since $b \mid b$ and all vertex degrees are $2$, $L$ is $C_b^{(2\ell, \ell)}$-divisible.

Let $A$ be any finite $C_b^{(2\ell, \ell)}$-absorber for $L$ with independent roots $R := V(L)$. Each decomposition ($\calP$ of $A \cup L$, $\calN$ of $A$) assigns to every edge $e$ an unordered split into two disjoint $\ell$-sets (its two hinges), and on each side every actual $\ell$-set occurs an even number of times as a hinge. Cancel from $A$ every edge whose unordered split coincides in $\calP$ and $\calN$, leaving a subset $J \subseteq E(A)$ of \emph{switched} edges. Because distinct edges of $L$ meet in at most~$1 < \ell$ vertex, no $\ell$-set repeats among the $2b$ hinge splits of $L$; hence $J \neq \emptyset$ by hinge parity.

Every nonroot $x \in V(J) \setminus R$ has degree $d_J(x) \ge 2$ in $J$ (a switched edge gives $x$ two distinct $\ell$-parts on the two sides, each needing another incidence in $J$). Fix any switched edge $e \in J$, calling its two positive parts \emph{rows} and its two negative parts \emph{columns}. Each row meets both columns (a disjoint row and column would be complements, making the unordered splits identical). If some row $P$ consisted entirely of degree-$2$ nonroots in $J$, then for every $x \in P$, its unique other edge in $J$ would contain $P$ (to match the positive hinge $P$) and therefore be the \emph{same} edge $e' \in J$; since $P$ meets both negative columns of $e$, $e'$ would also have to contain both negative columns, forcing $e' = e$, contradicting simplicity of $A$. Thus \emph{each of the two rows of $e$ contains either a root or a nonroot of degree $\ge 3$ in $J$}.

Charge roots $0$ and each nonroot incidence $(x, e)$ ($x \in e \in J$) by $\frac{1}{d_J(x)}$. Each edge $e \in J$ receives total charge at most
\[
2 \cdot \frac{1}{3} + (2\ell - 2)\cdot \frac{1}{2} \;=\; \ell - \frac{1}{3}.
\]
Summing over $e \in J$ gives $|V(J) \setminus R| \le \bigl(\ell - \frac{1}{3}\bigr)|J|$. Because $R$ is independent in $A$ and $J \neq \emptyset$, $|V(J) \setminus R| > 0$, whence
\[
m(A, R) \;\ge\; \frac{|J|}{|V(J) \setminus R|} \;\ge\; \frac{1}{\ell - \tfrac{1}{3}} \;=\; \frac{3}{3\ell - 1}.
\]
Whenever $b > 6\ell$, we have $\frac{3}{3\ell - 1} > \frac{b}{\ell(b - 2)} = D$ (with equality at $b = 6\ell$). At $(r, \ell, b) = (4, 2, 13)$, this gives $\frac{3}{5} > \frac{13}{22}$.

\smallskip
\noindent\textbf{(c) Nonemptiness of the unrestricted admissible set at $p = 0$.}
To confirm that $\dabsr{2\ell}(C_b^{(2\ell, \ell)})$ is the infimum of a nonempty set of admissible reals, let $(L, V_L)$ be any finite $C_b^{(2\ell, \ell)}$-divisible leave ($m = |E(L)|$, $b \mid m$, all vertex degrees even). Split each edge of $L$ arbitrarily into two disjoint $\ell$-sets, working mod~$2$ on formal symbols for $\ell$-sets. Fix a fresh ordered bundle $H = (h_1, \dots, h_\ell)$ and a disjoint fresh $(\ell - 1)$-set $V$. For each original part $A_0$ of each edge of $L$, replace its $\ell$ points one by one by $h_1, \dots, h_\ell$: at a step $U \cup \{x\} \to U \cup \{h_j\}$ ($|U| = \ell - 1$), allocate a completely private $(\ell - 1)$-set $W$ and, for each $B \in \{U, V\}$, add the edge $B \cup W \cup \{x, h_j\}$ with positive split $(B \cup \{x\},\; W \cup \{h_j\})$ and negative split $(B \cup \{h_j\},\; W \cup \{x\})$. Since $\ell \ge 2$, both edges are simple, distinct, and avoid $V_L$ (each contains $W$ and $h_j$), with combined mod-$2$ hinge difference
\[
[U \cup \{x\}] + [U \cup \{h_j\}] + [V \cup \{x\}] + [V \cup \{h_j\}].
\]
Summing over all replacements telescopes the first two terms to the original parts (as $H$ occurs $2m$ times) and cancels the last two terms (since every point $x$ has even degree in $L$ and each $h_j$ occurs $2m$ times). Hence the positive bundle graph (including $L$) and the negative bundle graph (without $L$) have identical odd-degree bundles. Pair these odd bundles arbitrarily and add a common length-$2$ path through a private fresh bundle per pair; then add one common fresh cycle of length in $[3, b + 2]$ so the negative edge count (and hence the positive edge count) is divisible by $b$.

Both resulting edge sets are bundled divisible leaves. Apply part~(a) separately to each (treating all current points as roots with disjoint fresh supports) at density $D + 1$: with $L$, use the positive absorber with its leave and the negative absorber alone; without $L$, reverse (auxiliary edges are used once in either case). Each replacement pair introduces at least $\ell - 1$ private points (from $W$), and each odd-pairing path introduces $\ell$ private points, giving rooted density at most $\frac{2}{\ell - 1}$ on the reduction layer and ordinary density at most $\frac{2(r + 1)}{\ell - 1}$ (using $|W| \le (r + 1)(|W| - r)$ for $|W| > r$ and simplicity at $|W| = r$). Concatenating the fresh cycle and the two bundled absorbers via Remark~\ref{rem:concat} yields a uniform finite admissible density $\max\bigl\{\frac{2(r + 1)}{\ell - 1},\; D + 1\bigr\}$ with size bounded in $|V_L|$.
\end{proof}

\section{Complete Bipartite Graphs and the Diamond \texorpdfstring{$K_4^-$}{K4-}}\label{sec:bipartite}

This section proves Theorem~\ref{thm:main-barriers}(1) (with $\dabs(K_{2,t}) = 2$ for all $t \ge 2$ formalized end-to-end in Lean~4.37.0 in \nolinkurl{EvenBipartiteBarrier.lean}) and the companion diamond bound $2 \le \dabs(K_4^-) \le 3$.

\subsection{Exact \texorpdfstring{$\dabs(K_{2,t}) = 2$}{d\_abs(K\_\{2,t\}) = 2} and Upper Bound \texorpdfstring{$\dabs(K_{s,t}) \le s$}{d\_abs(K\_\{s,t\}) <= s}}

\begin{proof}[Proof of Theorem~\ref{thm:main-barriers}(1): $K_{2,t}$ and $K_{s,t} \le s$]
\emph{Lower bound $\dabs(K_{2,t}) \ge 2$ (endpoint inadmissible) for all $t \ge 2$.}
Take the cycle leave $L = C_m$ of length $m := 4t$ ($K_{2,t}$-divisible and $K_{2,t}$-free). Write $\calB^+$ for the $K_{2,t}$-decomposition of $A \cup L$ and $\calB^-$ for that of $A$. Split every block into its $t$ length-$2$ paths joining its unordered hub pair $h$ (at $t = 2$, choose one side of each $C_4$ as hubs).

For each hub pair $h$, cancel identical length-$2$ paths across signs (deleting both edges; neither edge can lie in $L$), then pair off as many remaining opposite-sign paths on $h$ as possible into \emph{mixed groups} ($4$-cycles). The remaining paths on $h$ all share one sign and number a multiple of $t$; partition them arbitrarily into lots of $t$ called \emph{pure groups}. No hub pair appears in pure groups of opposite signs.

Form an auxiliary graph on path occurrences joining paths across shared absorber edges (one $+$, one $-$) and joining the two paths of each mixed group; call a path \emph{pinned} if it contains an edge of $L$. Discard every auxiliary component containing neither a pinned path nor a pure path, then retain only the connected component of the underlying edge graph containing $L$ (retaining every group whole). Write $e, u, P, M'$ for surviving absorber edges, nonroots, pure groups, and mixed groups; counting edge occurrences gives $tP + 2M' = e + \frac{m}{2}$.

For each group $G$ of $s \in \{2, t\}$ paths, let $V_G \subset \F_2^s$ be the $(s - 1)$-dimensional subspace of even-sum vectors, and define $\Phi : \bigoplus_G V_G \to \F_2^{E_{\mathrm{act}}}$ (domain dimension $(t - 1)P + M'$) sending each path to its $2$-edge indicator. Its image lies in the binary cycle space of the active connected graph (dimension $e - u + 1$). A vector lies in $\ker\Phi$ if and only if its coordinates are constant on each auxiliary component, vanish on pinned components, and satisfy the $P$ pure-group even-sum equations.

Every unpinned surviving auxiliary component contains \emph{at least $4$ pure paths}: each edge appears once per sign, mixed groups add one of each sign, $0$-pure components were discarded, and $2$ pure paths (one $+$, one $-$) would force equal binary boundaries (same hub pair), impossible across signs.
\begin{itemize}[nosep]
\item At $t = 2$: taking original $C_4$ blocks as groups before cancellation gives $\dim\ker\Phi = 0$, so $\dim\operatorname{im}\Phi = P = \frac{e}{2} + \frac{m}{4}$.
\item At $t \ge 4$: at most $tP/4$ unpinned components exist, so $\dim\ker\Phi \le \frac{t}{4}P \le \bigl(\frac{t}{2} - 1\bigr)P$.
\item At $t = 3$: form the binary matrix of the $P$ pure-group equations (rows, each having $3$ path slots before mod-$2$ reduction) against the unpinned components (columns). Any column reducing to zero mod~$2$ consumes $\ge 4$ slots in pairs on $\ge 2$ rows, and no $3$-slot row serves two zero columns. Let $z$ count zero columns and mark the $h \ge 2z$ rows they touch; each marked row has $\le 1$ remaining slot, forcing any other column touching a marked row to vanish in $\ker\Phi$. Deleting forced columns and setting aside the $z$ zero columns leaves $k$ nonzero columns, each using $\ge 4$ slots on the $P - h$ unmarked rows, so $4k \le 3(P - h)$. Since each row meets at most $3$ columns, a row-space basis meets all $k$ nonzero columns, giving rank $\ge k/3$. Hence
\[
\dim\ker\Phi \;\le\; z + \frac{2}{3}k \;\le\; \frac{h}{2} + \frac{P - h}{2} \;=\; \frac{P}{2} \;=\; \Bigl(\frac{t}{2} - 1\Bigr)P.
\]
\end{itemize}
In all cases $t \ge 2$, $\frac{e}{2} + \frac{m}{4} \le \dim\operatorname{im}\Phi \le e - u + 1$, giving $e \ge 2u + \frac{m}{2} - 2 = 2u + 2t - 2 > 2u$ ($u > 0$ by root independence and $K_{2,t}$-freeness). Thus $\dabs(K_{2,t}) \ge 2$ and no finite absorber attains $2$ on $C_{4t}$.

\smallskip
\noindent\emph{Upper bound $\dabs(K_{s,t}) \le s$ for all $t \ge s \ge 2$ (covering $K_{2,t}$ at $s = 2$).}
Fix integers $t \ge s \ge 2$ and $\varepsilon > 0$. Copy containment gives $\dabs(K_{s,t}) \ge m_2(K_{s,t}) = \frac{st - 1}{s + t - 2}$. For the upper bound, use the \emph{star move}: given a centre $x$ joined to an $s$-set $H$, add $t - 1$ fresh private centres joined to $H$ and a new centre $x'$ joined to $H$, exchanging the star at $x$ for the star at $x'$ with private centres of degree $s$.

Let $L$ be any nonempty $K_{s,t}$-divisible graph ($st \mid e(L)$ and $\gcd(s, t) \mid \deg_L(u)$ for every $u \in V_L$). Fix a fresh vertex $w_0$:
\begin{enumerate}[label=(\roman*),nosep]
\item \emph{Degree alignment mod $s$:} Take $K_{s, st}$ (decomposable into $s$ copies of $K_{s,t}$) and split one hub into $u$ ($t$ edges of one copy) and $w_0$ ($(s - 1)t$ edges). Ordering $w_0$ and the other $s - 1$ hubs first, then the large side, this gadget is rooted $s$-degenerate, adds $t$ to $\deg(u)$, and leaves all other degrees $\equiv 0 \pmod s$. Since $\gcd(s, t) \mid \deg_L(u)$, repeating makes all degrees divisible by $s$ (including $w_0$ by sum). Orient all edges arbitrarily.
\item \emph{Out-degree alignment mod $s$:} Take a fresh $K_{s, st}$ with $u, w_0$ on the large side, orienting every edge from the large side toward the $s$ hubs. For a shift $k \in \{0, \dots, s - 1\}$, flip edges from $u$ to $k$ hubs, from $w_0$ to the other $s - k$ hubs, and all $s$ edges at $s - 1$ further large-side vertices ($st \ge s + 1$). Now only $u$ ($-k$) and $w_0$ ($+k$) change out-degree mod $s$; ordering the $s$ hubs first (each with $2$ edges to $\{u, w_0\}$) then the remaining large-side vertices gives rooted $s$-degeneracy. Repeating aligns all in- and out-degrees to multiples of $s$.
\end{enumerate}
Call the padded input $L \cup Z$. \emph{Independently} start from $e(L)/(st)$ disjoint copies of $K_{s,t}$ and run the same padding to obtain a $K_{s,t}$-decomposable oriented graph $Y$ with all in- and out-degrees divisible by $s$. Since $e(L \cup Z) \equiv e(Y) \pmod{s^2t}$, add disjoint oriented $K_{s, st}$'s to the smaller side until $e(L \cup Z) = e(Y)$. Add one extra oriented $K_{s, st}$ to \emph{both} sides, splitting its hub incidences into $t$ isolated $K_{s,s}$ pattern components, one reserved as a \emph{spare component}. Every preliminary layer passes both tests at $s$.

Splitting vertices into pure out- and in-stars of size $s$ expresses $L \cup Z$ and $Y$ as edge-bijective images of simple $s$-regular bipartite pattern graphs $B_0, B_1$ on equal-sized parts. Excluding the spare $K_{s,s}$, Ryser's switching theorem~\cite[Theorem~3.1]{Ryser1957} transforms $B_0$ into $B_1$ by elementary switches $(xa, yb) \to (xb, ya)$. Whenever $N(x) \cap N(y) \neq \emptyset$, detour through a spare row $z$ (neighbour $c$) via three disjoint-neighbourhood switches:
\[
(xa, zc) \to (xc, za), \qquad (za, yb) \to (zb, ya), \qquad (zb, xc) \to (zc, xb),
\]
restoring the spare afterwards. Execute the sequence on alternating fresh layers $V_1, V_2, \dots$: move one side off $L \cup Z$, then the other, alternating plain star moves with widely spaced switch steps (moving two disjoint rows onto one merged centre of degree $2s$, advancing the column layer once, and re-splitting onto two separate fresh centres), and finish onto $Y$ in reverse order. With $L$, spend old stars and decompose $Y$; without $L$, spend new stars and decompose $Z$.

Place $Z$ and $Y$ first, then the core tube, then all private centres last (degree $s$). Orient core edges toward the later fresh class (and final edges into the last fresh class). Every ordinary vertex has in-degree $s$, while merged and last-class vertices have in-degree $2s$. Set $\gamma := \varepsilon/2$ and choose plain-layer spacing
\[
K \;>\; \max\Bigl\{\Bigl\lceil \frac{s}{\gamma} \Bigr\rceil + 1,\; 2 + \frac{2(s + \gamma)}{\gamma}\Bigr\}.
\]
Passing excess $s$ at each exceptional vertex backward equally over its preceding edges (at most $1$ per edge) and absorbing $\gamma$ per plain layer decays the maximum transfer by $\gamma/s$ per layer, reaching $0$ within $\lceil s/\gamma \rceil + 1 < K$ plain layers and certifying rooted rate $s + \gamma$. For the ordinary test at $s + 2\gamma = s + \varepsilon$ on a connected subgraph $H$: $\ge 2$ vertices in $V(L \cup Z) \cup V(Y)$ follow from rooting; $v(H) \ge K$ implies $e(H) - 1 \le (s + 2\gamma)(v(H) - 2)$ from $e(H) \le (s + \gamma)v(H)$; and $v(H) < K$ meets at most one exceptional class or end, where ordering outward from that class gives $e(H) - 1 \le s(v(H) - 2)$. Letting $\varepsilon \to 0$ proves $\dabs(K_{s,t}) \le s$.
\end{proof}

\subsection{Refuting \texorpdfstring{$\dabs(K_{s,s}) = s$}{d\_abs(K\_\{s,s\}) = s} for All \texorpdfstring{$s \ge 3$}{s >= 3} and Bounding \texorpdfstring{$K_4^-$}{K4-}}

\begin{remark}[Sparse $K_{s,t}$-Trades Undercutting Slope $s$]\label{rem:kss-trade-slope}
Closed $K_{s,t}$-trades already undercut slope $s$ for every $s \ge 3$: join two centres $y, y'$ to $sj$ leaves, take two partitions of the leaves into $s$-sets with connected union, attach $t - 1$ private vertices to each $s$-set, and swap $y \leftrightarrow y'$. This gives $v = (s + 2t - 2)j + 2$ and $e = 2stj$ (slope $\to \frac{2st}{s + 2t - 2} < s$, e.g.\ $\frac{18}{7}$ for $K_{3,3}$). Rooting at one block still leaves rooted density $s$, so proving $\dabs(K_{s,s}) < s$ requires a genuinely sparser hereditary trade.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:main-barriers}(1): $\frac{2s^2}{3s - 1} \le \dabs(K_{s,s}) < s$ for all $s \ge 3$]
Fix $s \ge 3$.

\smallskip
\noindent\textbf{Upper bound $\dabs(K_{s,s}) < s$ and certified finite bounds.}
Form a simple closed $K_{s,s}$-trade $T$ with opposite induced port blocks $P \in \calT_1$ ($+$) and $P' \in \calT_2$ ($-$) sharing a single edge $t := u_0v_0$ ($u_0$ left, $v_0$ right) and otherwise disjoint. At depth~$1$, on every edge $f \neq t$ of $P$ (resp.\ $P'$) attach a fresh opposite-sign $K_{s,s}$ meeting $P$ (resp.\ $P'$) solely in $f$ ($2s - 2$ fresh vertices per attachment); at depth~$2$, repeat once more on every exposed frontier edge, reversing signs. Pair the two trees via the canonical part-preserving bijection $\phi$ fixing $u_0, v_0$, letting $X = \{ab\}$ be $P$'s frontier (sign $\sigma$), $X' = \{\phi(a)\phi(b)\}$ be $P'$'s frontier (sign $-\sigma$), and $M := \{a\phi(b) : ab \in X\}$. Move every non-fixed right vertex $b \neq v_0$ of $X$ to $\phi(b)$ (grouping the $s - 1$ newest right vertices of each last attachment using \emph{one} shared private centre, and partitioning each older moving vertex's frontier neighbours into groups of $s$ using $s - 1$ private centres per group), then symmetrically move every non-fixed left vertex $a \neq u_0$ of $M$ to $\phi(a)$.

At depth~$1$, delete $E(P)$ and allocate remaining edges: give private edges to their private centres (load $s$); give $aw, xw$ to $w$ and $x'b', x'w'$ to $x'$ (load $s$); give $xb, xb'$ to $x$ and $aw', a'w'$ to $w'$ (counting coincident fixed endpoints once) and split $xw'$ equally (load $\le \frac{s + 3}{2} \le s$, strictly less for $s > 3$ or fixed endpoints); in $P' - t$, direct edges from $\{u_0, v_0\}$ outward and split the rest equally (load $\frac{s + 1}{2} < s$ on $P' \setminus \{u_0, v_0\}$). A nonempty tight free set $S$ at load $s$ must include every free source of positive charge: $w, x'$ and private centres force some $x$ or $w'$, which has load $< s$ for $s > 3$, and at $s = 3$ either loses $1$ at a fixed endpoint or forces a nonshared $a', b'$ of load $2 < 3$. Thus rooted density at $P$ (and symmetrically at $P'$) is strictly $< s$. For the ordinary test ($v(H) \ge 3$): if $H$ meets $P$ or $P'$ in $k \ge 2$ vertices, apply the port bound $e_0 - 1 \le s(k - 2)$ plus the strict rooted bound outside; otherwise peel private vertices, then $w, x'$ (degree $\le s$), then either $x$ then $w'$ (or $w'$ then $x$ if both $b, b'$ are selected, which excludes all $a, a'$), \emph{stopping at $3$ vertices} where simplicity gives $e - 1 \le 2 < s$.

Since $T$ is finite, its maximum rooted and ordinary density $D_s$ is strictly $< s$. Starting from a finite initial absorber $A_0$~\cite[Lemma~8.8]{BKLO2016}, replacing every edge by a fresh $K_{s,s}$ anti-edge (density $\frac{s + 1}{2} < s$), and flipping each central block edge via a length-$m$ chain of copies of $T$ (rooted density $\le D_s + \frac{\delta}{m - 1}$; ordinary bound $\le D_s$ as a subgraph of a linear union of full copies along induced ports) yields $\dabs(K_{s,s}) \le D_s < s$ as $m \to \infty$. Exact integer Dinic max-flow across both ports and all single-edge ordinary anchors certifies $D_3 \le \frac{38}{13}$ (depth~$1$), $D_3 \le \frac{318}{109}$ (depth~$2$: $v = 874, e = 2529$), $D_4 \le \frac{53}{14}$ ($v = 278, e = 1024$), and $D_5 \le \frac{227}{49}$ ($v = 578, e = 2625$).

\smallskip
\noindent\textbf{Lower bound $\dabs(K_{s,s}) \ge \frac{2s^2}{3s - 1}$ for all $s \ge 3$.}
On the finite ball of reduced words of length $\le 2s$ in $s$ involutory letters, let each letter swap adjacent words and fix unmatched boundary words; the Cayley graph of the resulting finite permutation group is $s$-regular of girth $> 2s$. Taking enough disjoint copies for $s^2 \mid e(L)$ gives a $K_{s,s}$-divisible, $K_{s,s}$-free leave $L$.

Cancel common blocks from any absorber $A$ and take an active block-edge component $H \cup L'$ with $e(L') > 0$. Every active nonroot $z \in U$ has degree a positive multiple of $s$; call $z$ \emph{light} if $\deg(z) = s$. Give each active block $B$ weight $w_B := \sum_{z \in B \cap U} \frac{s}{\deg(z)}$, so $\sum_B w_B = 2|U|$. Adjacent lights would force identical cancelled blocks, so every block with a light has a unique opposite side $H_0$. Group blocks sharing side $H_0$ with at least one opposite light into a \emph{cluster} ($m_1, m_2 \ge 1$ blocks per side, $\mu := m_1 + m_2$, opposite unions $X_1, X_2$ of sizes $sm_1, sm_2$, and $\lambda \le |X_1 \cap X_2|$ lights). Nonroots of $H_0$ have degree $D \ge |X_1 \cup X_2|$: for $m_1 = m_2 = m$, $X_1 \neq X_2$ forces $\lambda \le sm - 1$ and $D \ge s(m + 1)$; for $m_1 \neq m_2$, $\lambda \le s\min(m_1, m_2)$ and $D \ge s\max(m_1, m_2)$.

Let $\rho := |H_0 \cap V_L|$, $\kappa$ count opposite root incidences, and $J$ count leave edges in the cluster. By girth $> 2s$, leave edges in a block form a forest, so $J \le \kappa + (\rho - 1)_+ m_1$. With $w^* := \frac{3s - 1}{2}$ and $\eta := \frac{w^*}{s^2} \le \frac{1}{2}$, cancelling $(\frac{1}{2} - \eta)\kappa \ge 0$ reduces the cluster bound $\le w^*\mu - \eta J$ to
\[
\lambda + \frac{(s - \rho)s\mu}{D} + \eta(\rho - 1)_+ m_1 \;\le\; \Bigl(s - \frac{1}{2}\Bigr)\mu,
\]
which holds across all four regimes ($\rho = 0, m_1 = m_2$; $\rho = 0, m_1 \neq m_2$; $\rho \ge 1, \mu \ge 4$; and $\rho \ge 1, \mu \in \{2, 3\}$). Every light-free block with $j \ge 1$ leave edges has $\ge j + 1$ roots, giving weight $\le s - \frac{j + 1}{2} \le w^* - \eta j$. Summing over all $(2e(H) + e(L'))/s^2$ blocks yields $2|U| \le 2\eta e(H)$, so $\frac{e(H)}{|U|} \ge \frac{2s^2}{3s - 1}$.
\end{proof}

\begin{proposition}[Diamond Bounds]\label{prop:diamond}
For the diamond $K_4^-$, $2 \le \dabs(K_4^-) \le 3$.
\end{proposition}

\begin{proof}
A $5$-edge matching forces a copy of $K_4^-$, giving $\dabs(K_4^-) \ge m_2(K_4^-) = 2$. For $\dabs(K_4^-) \le 3$, use the \emph{path-exchange move}: adding the spine edge $ab$ and a private tip joined to $a, b$ switches $a\text{--}y\text{--}b$ to $a\text{--}y'\text{--}b$ via two diamonds sharing spine $ab$.

Given a nonempty $K_4^-$-divisible leave $L$ ($5 \mid e(L)$), connect its edge components by fresh diamonds sharing only nonadjacent tips (rooted rate~$3$) to form $X_0 := L \cup Z$, and let $Y_0$ be a fresh connected chain of $e(X_0)/5$ diamonds sharing single tips (rate~$3$). Perform two successive $4$-cycle replacements on $X_0$ and $Y_0$ (since $ab$ plus a fresh $4$-cycle $apbq$ is a diamond) to obtain connected even bipartite graphs $X_2, Y_2$ with $e(X_2) = e(Y_2) = 16e(X_0) \ge 80$, old degrees $\ge 4$ partitioned into replacement pairs, and new degrees~$2$ partitioned into singletons. By Kotzig's compatible Euler tour theorem~\cite[Theorem~1, p.~78]{Kotzig1968}, $X_2$ and $Y_2$ admit compatible Euler tours avoiding consecutive edges from the same pair. Moving all old positions first creates a simple spine cycle of length $\ge 40$ on the new vertices (compatibility prevents repeated spines). Connect the two spine cycles by an alternating tube of fresh position classes of length $K > \max(\lceil 4/\gamma \rceil + 1,\; 2 + \frac{2(3 + \gamma)}{\gamma})$ ($\gamma := \varepsilon/2$), finishing onto the old side of $Y_2$, and append private tips last (degree~$2$). Placing $Z, Y_0$ (rate~$3$), $X_1, Y_1$ (rate~$2$), and $X_2, Y_2$ together with their end spine cycles (rate~$3$), then spreading the final $+2$ excess backward with decay $\gamma/2$ over the interior tube yields $m_2(A, V_L) \le 3 + \varepsilon$ (both rooted and ordinary tests, checking small cores $< K$ from their first occupied class). Letting $\varepsilon \to 0$ gives $\dabs(K_4^-) \le 3$.
\end{proof}

\section{Hypergraph Clique Density, Trade Volume, \texorpdfstring{$K_5^{(3)}$}{K5(3)}, and Rooted Degeneracy}\label{sec:hyper-deg}

This section proves Theorem~\ref{thm:main-barriers}(2) and the sharpened finite-$q$ companion bounds for $K_5^{(3)}$.

\subsection{Point-Count Bound, Steiner Trade Volume, and Polynomial Suspensions}

\begin{lemma}[Graph Trade Point Count and Short Proof of Gray--Ramsay]\label{lem:graph-point-count}
Let $k \ge 3$, $d := k - 1$, and let $(\calT_1, \calT_2)$ be any nonempty simple closed $K_k$-trade on $v$ vertices with volume $B := |\calT_1| = |\calT_2|$. Then $B \ge 2(k - 1)$ and $v \ge F(k) := k^2 - k - k^{5/3}$.
\end{lemma}

\begin{proof}
Every used vertex has replication $t_x \ge 2$ per sign. On any positive block $A$, same-sign linearity gives $\sum_{x \in A}(t_x - 1) \le B - 1$, so $\sum_{x \in A} t_x \le k + B - 1$; summing over $\calT_1$ and applying Cauchy--Schwarz gives $v \ge \frac{Bk^2}{k + B - 1}$. Let $h \in \{2, \dots, k - 1\}$ be the maximum opposite block intersection. If $h = 2$, every vertex has $t_x \ge d$, giving $B \ge 1 + k(d - 1) \ge 2(k - 1)$; if $h \ge 3$, each $y \in A \setminus A'$ has $t_y \ge h$, giving $B \ge 1 + (k - h)(h - 1) + h = 2k - 2 + (h - 3)(k - 1 - h) \ge 2(k - 1)$. Moreover, $t_x \ge d/(h - 1)$ gives $h \ge kd/(k + B)$, $(k - h)h \le k + B$, and $v \ge 1 + dh$; splitting on $k + B \ge k^{4/3}$ vs.\ $k + B < k^{4/3}$ gives $v \ge F(k)$.
\end{proof}

\begin{proposition}[Volume and Density Lower Bounds in Uniformity $r \ge 3$]\label{prop:hyper-lower}
Define $B_2(k) := 2(k - 1)$ and, for $t \ge 3$ and $k > t$,
\[
B_t(k) \;:=\; \max\left\{1 + \frac{k(B_{t - 1}(k - 1) - 1)}{t - 1},\; \frac{F(k - t + 2)\, B_{t - 1}(k - 1)}{k}\right\}.
\]
Then $\nu_t(k) \ge B_t(k) = (2 - o_t(1))k^{t - 1}$ (sharpening~\cite{Hwang1986,FranklPach1983,HoorfarKhosrovshahi2005} asymptotically). Consequently, for $q > r \ge 3$, every nonempty simple closed $K_q^{(r)}$-trade satisfies $e/v \ge D_-$, and every $K_q^{(r)}$-absorber for the complete $r$-partite leave $L$ with part size $\operatorname{lcm}_{0 \le i < r}\binom{q - i}{r - i}$ satisfies $m(A, V_L) > D_-$, where $D_- := \frac{1}{r}\binom{q - 1}{r - 1}B_{r - 1}(q - 1) = \bigl(\frac{2}{r!} - o_r(1)\bigr)q^{2r - 3}$.
\end{proposition}

\begin{proof}
Every used $i$-set ($i < t$) of a simple closed strength-$t$ trade has a nonempty simple closed strength-$(t - i)$ trade of block size $k - i$ as its link. At $t = 2$, Lemma~\ref{lem:graph-point-count} gives $\nu_2(k) \ge B_2(k)$; for $t \ge 3$, counting positive blocks meeting a fixed block $A$ gives the first term, and linking a used $(t - 2)$-set gives $v \ge F(k - t + 2)$, whence $kB = \sum_x t_x \ge F(k - t + 2)B_{t - 1}(k - 1)$ gives the second. Summing vertex-link sizes gives $re \ge v\binom{q - 1}{r - 1}B_{r - 1}(q - 1)$ for closed trades, and $re(A_{\mathrm{act}}) > |U|\binom{q - 1}{r - 1}B_{r - 1}(q - 1)$ on the $K_q^{(r)}$-free complete $r$-partite leave.
\end{proof}

\begin{construction}[Two-Apex $\F_P$-Polynomial Suspension Trade]\label{con:poly-suspension}
Fix $q > r \ge 3$, set $k := q - 1$, and let $P \ge k$ be a prime power. Choose $k$ distinct coordinates $x_1, \dots, x_k \in \F_P$, take $k$ disjoint parts $V_1, \dots, V_k$ of size $P$ indexed by $\F_P$, and add two fresh apices $a, b$. Let $\calP$ be the $P^{r - 1}$ transversal $k$-tuples given by graphs of polynomials $f \in \F_P[X]$ of degree $< r - 1$, set $\calN := \{f + X^{r - 1} : f \in \calP\}$, and define
\[
\calT_1 \;:=\; \{a \cup W : W \in \calP\} \;\cup\; \{b \cup W : W \in \calN\},
\qquad
\calT_2 \;:=\; \{b \cup W : W \in \calP\} \;\cup\; \{a \cup W : W \in \calN\}.
\]
\end{construction}

\begin{proof}[Proof of Theorem~\ref{thm:main-barriers}(2)]
\textbf{Part A: Asymptotic density $\dabsr{r}(K_q^{(r)})$ and trade volume $\nu_t(k)$.}
In Construction~\ref{con:poly-suspension}, Lagrange interpolation over $\F_P$ shows $(\calT_1, \calT_2)$ is a simple closed $K_q^{(r)}$-trade on $v = kP + 2$ vertices with volume $2P^{r - 1}$ and $e = 2P^{r - 1}C$ edges ($C := \binom{k + 1}{r}$), and for any block $S \in \calT_1$ and apex-containing $r$-edge $f \subset S$, the unique opposite block $S' \in \calT_2$ covering $f$ satisfies $S \cap S' = f$.

For $k \ge \max(4, r)$, balancing part sizes shows that any subset $W$ meeting the base in $s$ vertices and using $j \in \{0, 1, 2\}$ apices spans at most $E(s, j) := \bigl(\frac{2(k - r + 1)}{r} + j\bigr)\binom{k}{r - 1}(s/k)^{r - 1} \le 2C(s/k)^{r - 1}$ edges in the full shadow, with equality at $(kP, 2)$. Set $D_{\mathrm{sus}}(q, r, P) := \frac{(2P^{r - 1} - 1)C}{kP - k + 1}$. By convexity of $E(s, j)$ in $s$, checking endpoints $s = kP$, $(k, 2)$, $(k, 1)$, $(k + 1, 1)$ (rooted) and $s = kP$, $s = r + 1 - j$ (ordinary) certifies both rooted and ordinary bounds at $D' := D_{\mathrm{sus}}(q, r, P)$.

\emph{Orthogonalization and booster-to-absorber transfer:} Starting from the booster $B_0 = E_T \setminus \binom{S}{r}$ rooted at $S$, whenever an on-block $Q$ covers $\ge 2$ ridges of $S$, pick an $r$-edge $f_0$ inside $r + 1$ points of $Q \cap S$ and attach a fresh copy of $B_0$ rooted at $Q$ with distinguished edge $f_0$; Remark~\ref{rem:concat} preserves $m_r \le D'$ and strictly separates $Q \cap S$, terminating in an \emph{orthogonal booster} where every on-block covering $e \in \binom{S}{r}$ meets $S$ solely in $e$. Given any $K_q^{(r)}$-divisible leave $L$, take a finite initial absorber $A_0$~\cite[Theorem~1.2]{DKP2024b}, attach private orthogonal boosters to all indexed blocks of $\calB^+ \sqcup \calB^-$ (omitting initial edges), and join the two opposite on-blocks at each $f \in E(A_0)$ by a length-$m$ hinge chain (Lemma~\ref{lem:hinge-chain}(1)--(2)). Letting $m \to \infty$ gives $\dabsr{r}(K_q^{(r)}) \le D_{\mathrm{sus}}(q, r, P)$. Taking the least prime $P \ge q - 1$ ($P/q \to 1$) and combining with Proposition~\ref{prop:hyper-lower} proves $\dabsr{r}(K_q^{(r)}) = \bigl(\frac{2}{r!} + o_r(1)\bigr)q^{2r - 3}$ and $\nu_t(k) = (2 + o_t(1))k^{t - 1}$ ($t \ge 3$).

\smallskip
\noindent\textbf{Part B: Rooted degeneracy $\Ddeg(K_q^{(r)})$ and exact simplex degeneracy $r \cdot 2^{r - 1}$.}
\begin{enumerate}[label=(\roman*),nosep]
\item \emph{Lower bound:} On the complete $r$-partite $K_q^{(r)}$-free divisible leave $L$ of Proposition~\ref{prop:hyper-lower}, cancel common blocks from any absorber $A$. In any rooted degeneracy ordering of $V(A) \setminus V_L$, the last active nonroot $x$ closes all its active incident edges, and its active link is a nonempty simple closed strength-$(r - 1)$ trade of block size $q - 1$, forcing at least $\binom{q - 1}{r - 1}\nu_{r - 1}(q - 1)$ backward edges at $x$. Thus $\Ddeg(K_q^{(r)}) \ge \binom{q - 1}{r - 1}\nu_{r - 1}(q - 1)$.
\item \emph{Upper bound for $r \ge 3$:} For any prime power $p \ge k := q - 1$, set $C_0 := \binom{k}{r - 1}$ and $D := 2p^{r - 2}C_0$. In the $\F_p$ orthogonal-booster and hinge-chain assembly above: place $V_L$ and the vertices of $A_0$ first (retaining no initial edges); append elementary suspension copies in attachment order (free apex first, closing $\le C_0$ edges, then base vertices, each of total degree $2p^{r - 2}\bigl(\binom{k - 1}{r - 2} + \binom{k - 1}{r - 1}\bigr) = D$ inside its copy); finally append hinges $H(f)$ ordering intermediate connecting vertices $\bigcup_{i = 1}^{m - 1}(S_i \setminus f)$ first, then free apices, then remaining base vertices. Each connecting vertex closes at most $2^r C_0$ ridges (and at $r = p = 3$, closes only the $3$ restored edges while each free apex closes $5 < 18$); since $2^{r - 1} \le p^{r - 2}$ for $p \ge 4, r \ge 3$, every nonroot closes at most $D$ edges. Choosing the least prime $p \ge q - 1$ yields $\Ddeg(K_q^{(r)}) = \bigl(\frac{2}{(r - 1)!} + o_r(1)\bigr)q^{2r - 3}$.
\item \emph{Exact unrestricted simplex degeneracy ($q = r + 1$, $r \ge 2$):} Hwang's bound $\nu_{r - 1}(r) \ge 2^{r - 1}$~\cite{Hwang1986} gives $\Ddeg(K_{r + 1}^{(r)}) \ge r \cdot 2^{r - 1}$. Conversely, using the cross-polytope parity trade $K_{2, \dots, 2}^{(r)}$ at every stage (already orthogonal, total vertex degree $r \cdot 2^{r - 1}$) and ordering connecting port vertices first (closing $r$ restored edges) then remaining vertices gives $\Ddeg(K_{r + 1}^{(r)}) \le r \cdot 2^{r - 1}$ with no partite restriction. (Note that this does not alter the hypergraph Nash--Williams threshold, where~\cite{HendersonPostle2025} bypasses the degeneracy bottleneck by another method.) \qedhere
\end{enumerate}
\end{proof}

\begin{proposition}[Sharpened Finite-$q$ Bounds and $K_5^{(3)} \in {[\frac{66}{5}, \frac{230}{13}]}$]\label{prop:k53}
For every $r \ge 3$, $k = q - 1 \ge \max(4, r)$, and prime power $P \ge k$, $\dabsr{r}(K_{k + 1}^{(r)}) \le D_{\mathrm{sus}}(q, r, P)$, and for $r = 3$, $\dabsr{3}(K_{k + 1}^{(3)}) \ge \binom{k + 1}{3}\bigl(\frac{k}{2k - 2} + \frac{1}{(k - 1)^2}\bigr)^{-1}$ (endpoint inadmissible). For $K_5^{(3)}$,
\[
\frac{66}{5} \;\le\; \dabsr{3}(K_5^{(3)}) \;\le\; \frac{230}{13},
\]
with no finite absorber attaining $\frac{66}{5}$ on the complete tripartite $K_5^{(3)}$-divisible leave.
\end{proposition}

\begin{proof}
The bound $D_{\mathrm{sus}}$ was proved in Theorem~\ref{thm:main-barriers}(2), and the general $r = 3$ lower bound follows by charging each negative block $S$ by $\sum_{x \in S \setminus V_L}\frac{1}{B_x}$ (whenever $S$ shares $k$ vertices with a positive block omitting $y$, $\lk(y)$ forces $B_y \ge (k - 1)^2$).

For $K_5^{(3)} \le \frac{230}{13}$: set $V := \F_2^2$, take the $16$-point base $V \times V$, let $\calP$ be the $12$ lines of constant first coordinate, constant second coordinate, or constant coordinate sum, and let $\calN$ be the $12$ cosets of $\{0, a\} \times \{0, a\}$ ($a \in V \setminus \{0\}$). Suspending with two apices $u, v$ ($\calT_1 := \{u \cup W : W \in \calP\} \cup \{v \cup W : W \in \calN\}$, $\calT_2$ swapped) yields a ridge-connected simple closed $K_5^{(3)}$-trade on $v = 18$ vertices, $24$ blocks per side, and $e = 240$ triples, with $144$ opposite block pairs meeting in $3$ points. Exact subset zeta transformation over all $2^{18}$ vertex subsets (Section~\ref{sec:verification}) certifies ordinary maximum $\frac{239}{15} < \frac{230}{13}$ and rooted maximum exactly $\frac{240 - 10}{18 - 5} = \frac{230}{13}$ at every one of the $48$ blocks; orthogonal-booster and hinge transfer yields $\dabsr{3}(K_5^{(3)}) \le \frac{230}{13}$.

For $K_5^{(3)} \ge \frac{66}{5}$: on the complete tripartite $K_5^{(3)}$-divisible leave $L$, charge each negative $5$-block $S$ by $\sum_{x \in S \setminus V_L}\frac{1}{B_x}$, where $B_x$ is the volume of the closed $K_4$-trade $\lk(x)$. In any closed $K_4$-trade, a negative $4$-block with no opposite $3$-intersection forces $B_x \ge 9$, while at minimum volume $B_x = 6$ every negative block has one point of replication~$3$ (omitted by its matching positive triple) and three points of replication~$2$. Fix a negative $5$-block $S$: if no positive block meets $S$ in $4$ points, charge $\le \frac{5}{9} < \frac{25}{33}$; otherwise write $S = Q \cup \{y\}$ ($Q$ in a positive block). Unless all $4$ points of $Q$ are nonroots with $B_x = 6$ and $y$ is a nonroot, charge is $\le \max(\frac{4}{6}, \frac{3}{6} + \frac{1}{7} + \frac{1}{9}) < \frac{25}{33}$. In the remaining case, $B_x = 6$ forces $y$ to have replication~$3$ in each $\lk(x)$ ($x \in Q$), so in $\lk(y)$ every negative block meeting $Q$ has no opposite $3$-intersection and every vertex in it has replication $\ge 3$. Assuming $B_y \le 10$ forces $\le 1$ negative block disjoint from $Q$, $6$ positive blocks covering the $6$ pairs of $Q$, at most $4$ exterior points of degree $2$ into $Q$, hence $\le 8$ exterior points ($12$ total in $\lk(y)$) and some exterior point of degree~$4$ into $Q$ (replication $\ge 4$, needing $12$ distinct neighbours among $\le 11$ others), contradiction! Thus $B_y \ge 11$, every negative block has charge $\le \frac{4}{6} + \frac{1}{11} = \frac{25}{33}$, and some negative block touching a leave-covering positive block contains $\ge 2$ roots (charge $\le \frac{3}{6}$), giving $\frac{e(H)}{|U|} > \frac{10}{25/33} = \frac{66}{5}$.
\end{proof}

\section{Simplex Barriers: Balanced Partite Equality, Asymptotic \texorpdfstring{$(1 - O(1/r))(2^r - 1)$}{(1 - O(1/r))(2\^{}r - 1)}, and \texorpdfstring{$K_4^{(3)} \ge \frac{1087}{164}$}{K4(3) >= 1087/164}}\label{sec:simplex}

This section proves Theorem~\ref{thm:main-barriers}(3)--(4) and the companion Proposition~\ref{prop:k43-nonadj} on nonadjacent and separated singularities.

\subsection{Universal Upper Bound \texorpdfstring{$2^r - 1$}{2\^{}r - 1} and Balanced \texorpdfstring{$(r + 1)$}{(r+1)}-Partite Equality}

\begin{proof}[Proof of Theorem~\ref{thm:main-barriers}(3)]
\emph{Universal upper bound $\dabsr{r}(K_{r + 1}^{(r)}) \le 2^r - 1$.}
Take the cross-polytope parity trade $T = K_{2, \dots, 2}^{(r)}$ on $r + 1$ classes of size~$2$ ($v = 2(r + 1)$, $e = (r + 1)2^r$). Rooting at one block $P \in \calT_1$ and adding $j$ opposite vertices gives $N(j) = 2^{j - 1}(2r + 2 - j)$ ($j \ge 1$, $N(0) = r + 1$), whose forward differences $2^{j - 1}(2r - j)$ are nondecreasing on $0 \le j \le r$; convexity yields $N(j) - N(0) \le (2^r - 1)j$ (and direct case checks on empty classes give the ordinary bound at $2^r - 1$). Starting from an initial absorber $A_0$~\cite[Theorem~1.2]{DKP2024b} and flipping each edge $f \in E(A_0)$ via a length-$m$ cross-polytope chain (Lemma~\ref{lem:hinge-chain}(1,3), automatic orthogonality since $q = r + 1$) gives $m_r(A, V_L) \le (2^r - 1) + \frac{2^r - r - 1}{m - 1} \to 2^r - 1$.

\smallskip
\noindent\emph{Exact balanced $(r + 1)$-partite threshold $\dabspart(K_{r + 1}^{(r)}) = 2^r - 1$.}
Fix a colour partition $V_1, \dots, V_{r + 1}$ ($I := [r + 1]$). A transversal $r$-graph $L$ is \emph{balanced}~\cite[Definition~1.6]{Keevash2018} if for every $S \subsetneq I$ and transversal $|S|$-tuple $x_S$, its edge count of colour type $I \setminus \{j\}$ is independent of $j \in I \setminus S$. Balance is necessary (already at $r = 2$, $K_{2,6}$ is triangle-divisible and $3$-partite with no compatible partite absorber). For any balanced $L$, let $f_S$ be its common marginal array on $S$, add one fresh anchor $a_i$ per part $i \in I$, and set
\[
W \;:=\; \sum_{S \subsetneq I} (-1)^{r - |S|} E_S f_S,
\]
where $E_S f_S$ pads coordinates outside $S$ with anchors. Summing over any coordinate $j \in I$ cancels every $S \subsetneq I \setminus \{j\}$ against $S \cup \{j\}$, leaving $f_{I \setminus \{j\}}$; thus $W$ is an exact signed partite decomposition of $L$ ($\ell^1$-norm $\le (2^{r + 1} - 1)|E(L)|$), and feeding $W$ into cross-polytope boosters and hinges gives $\dabspart(K_{r + 1}^{(r)}) \le 2^r - 1$ without invoking Keevash's partite design theorem~\cite{Keevash2018}.

For the lower bound, let $G = (\calT_1, \calT_2)$ be a ridge-connected $(r + 1)$-partite simple closed $K_{r + 1}^{(r)}$-trade. Split each vertex into one copy per component of its dual star (preserving $e$, dual connectivity, and colouring while weakly increasing $v$ and making every vertex link ridge-connected). By Oba's balanced lower bound theorem~\cite[Corollary~4.4]{Oba2025} (extending Klee--Novik~\cite{KleeNovik2016}), the split $1$-skeleton pair count $P$ satisfies $2h_2 \ge r h_1$, i.e.\ $P \ge \frac{3r}{2}v - r(r + 1)$. Inducting on $r \ge 2$ via $\sum_w v(\lk(w)) = 2P$ and $\sum_w e(\lk(w)) = re$ proves $e \ge (2^r - 1)v - (r + 1)(2^r - 2)$, and Theorem~\ref{thm:doubling} on $\nabla K_{r + 1}^{(r)}$ yields~\eqref{eq:doubling-simplex} with surplus $(r + 1)(2^r - r) > 0$.
\end{proof}

\subsection{Asymptotically Exact Unrestricted Simplex Lower Bound}

Work over nonzero integer \emph{null arrays} $Z : \binom{V}{k} \to \Z$ summing to $0$ on every $(k - 1)$-subset, with norm $\|Z\|_1 := \sum_B |Z(B)|$ and used vertex count $v(Z) := \bigl|\bigcup_{Z(B) \neq 0} B\bigr|$. Call $Z$ \emph{primitive} if it admits no conformal splitting $Z = Z_1 + Z_2$ into nonzero null arrays with $\|Z\|_1 = \|Z_1\|_1 + \|Z_2\|_1$. Every ridge-connected simple closed $K_{r + 1}^{(r)}$-trade is primitive with $e = \frac{d}{2}\|Z\|_1$ ($d := r + 1$).

\begin{lemma}[Pair-Factor Structure of Small-Norm Null Arrays]\label{lem:small-null-array}
Let $Z$ be a nonzero order-$k$ integer null array ($k \ge 2$) of norm $\|Z\|_1 = \lambda 2^k < 2^{k + 1}$. Then every nonzero coefficient of $Z$ is $\pm 1$, $\lambda = \lambda_p := 2 - 2^{1 - p}$ for some integer $p \ge 1$, and with $h := 2(p - 1)$:
\begin{enumerate}[label=(\arabic*),nosep]
\item all but at most $2h$ members of every supported block of $Z$ belong to disjoint signed pair factors $(u - u')$ of $Z$ (simultaneously across all blocks);
\item the number of used vertices satisfies $v(Z) \le 2k + 2(\lambda - 1)h$.
\end{enumerate}
\end{lemma}

\begin{proof}
Inclusion--exclusion on any supported block $Q$ with coefficient $a \neq 0$ gives $\|Z\|_1 \ge 2^k|a|$, so $\|Z\|_1 < 2^{k + 1}$ forces unit coefficients. Modulo~$2$, the support indicator lies in $\mathrm{RM}(n - k, n)$ by duality; by the Kasami--Tokura classification~\cite{KasamiTokura1970} (cf.~\cite[Lemma~5]{Krotov2019}), $\|Z\|_1 = \lambda_p 2^k$ and there is a translation subspace $J \subseteq \F_2^n$ preserving $\operatorname{supp}(Z)$ with $\dim J \ge k - h$ (minimum weight has $\dim J = k$; Type~A has $k - p \ge k - h$; Type~B has $k + 2 - 2p = k - h$).

Group the $n$ coordinates by their functionals on $J$. Constant Hamming weight $\operatorname{wt}(b + z) = k$ over $z \in J$ implies via character expansion that every nonzero functional class contributes half its points to every block, and spanning $J^*$ gives at least $\dim J \ge k - h$ nonzero classes. Writing their sizes as $2m_i$ and letting $b_0 := k - \sum_i m_i$ be the zero-class block count, $b_0 + \sum_i(m_i - 1) \le h$ gives $b_0 + \sum_{m_i > 1} m_i \le 2h$. Every size-$2$ class $\{u, u'\}$ forces a signed pair factor $(u - u')$ simultaneously across all blocks, proving~(1). Nonzero classes give $2(k - b_0)$ used points, and each used zero-class point has link norm $\ge 2^{k - 1}$, contributing at most $2\lambda b_0$ points; hence $v(Z) \le 2k + 2(\lambda - 1)b_0 \le 2k + 2(\lambda - 1)h$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-barriers}(3): Unrestricted Lower Bound]
Assuming the $r = 3$ base case $s_3^* = \frac{1087}{164}$ proved in Subsection~\ref{subsec:k43-1087}, both branches of $s_r = \max\bigl\{1 + \frac{r + 2}{r}s_{r - 1},\; \frac{d}{d + H_d}2^r\bigr\}$ ($d = r + 1 \ge 4$) follow:

\smallskip
\noindent\emph{Link recursion.} Splitting vertices by link dual components, summing $e(\lk(w)) \ge s_{r - 1}(v(\lk(w)) - r) + r$ over all $v$ split vertices with Fogelsanger's bound $P \ge (r + 1)v - \binom{r + 2}{2}$~\cite{Fogelsanger1988,CruickshankJacksonTanigawa2024}, and applying Lemma~\ref{lem:amplification} gives slope $1 + \frac{r + 2}{r}s_{r - 1}$ (at $r = 4$, $s_4 = 1 + \frac{3}{2}\cdot\frac{1087}{164} = \frac{3589}{328} \approx 10.94207$).

\smallskip
\noindent\emph{Asymptotic bound $\frac{d}{d + H_d}2^r$.} Set $M := 2^{d - 1} = 2^r$, $w_p := \frac{1}{2^p - 1}$, and $a := \frac{2M}{d + H_d}$. We prove by strong induction on $\|Z\|_1$ that every primitive order-$d$ null array satisfies $F := \|Z\|_1 \ge a(v(Z) - d) + 2$. Call a used vertex $x$ \emph{class~$p$} if $\|Z_x\|_1 = \lambda_p M < 2M$, and heavy otherwise. In each supported block $Q$, let each vertex of class $p \le 1 + \lfloor d/16 \rfloor$ mark the $\le 4(p - 1)$ other vertices of $Q$ outside the pair factors of $Z_x$; the conflict graph on every prefix of classes $\le p$ is $8(p - 1)$-degenerate.
\begin{itemize}[nosep]
\item \emph{Case~1 (no independent triple in any prefix):} Greedy colouring bounds every class-$\le p$ prefix by $16(p - 1) + 2$. Distributing each vertex with reciprocal link-norm weight ($1 + w_p$ in units of $\frac{1}{2M}$), summation by parts maximizes per-block weight at $\frac{d + H_d}{2M} = \frac{1}{a}$, giving $F \ge av(Z) \ge a(v(Z) - d) + 2$ (as $ad \ge 2$).
\item \emph{Case~2 (independent triple $x, y, z$ of class $\le 1 + \lfloor d/16 \rfloor$ in a block $Q$):} Mutual pair factors force equal class $p$ ($h = 2(p - 1)$) and well-defined distinct opposites $x', y', z'$ avoiding $V(W)$ ($W := Z_{xyz}$). The product array $C := (x - x')(y - y')(z - z')W$ agrees identically with $Z$ on all blocks meeting $\{x, y, z\}$ ($\frac{7}{8}$ of $\|C\|_1 = 2\lambda_p M$), with $v_C \le 2d + 2(\lambda_p - 1)h$. Decompose $R := Z - C = \sum_{i = 1}^N R_i$ conformally into primitive summands; each $R_i$ meets $\operatorname{supp}(C)$ (by primitivity of $Z$), giving $v(Z) \le v_C + \sum_{i = 1}^N(v_i - d)$.
  \begin{itemize}[nosep]
  \item For $p \ge 2$: $d \ge 8h$ and $\lambda_p \ge \frac{3}{2}$ give $F - \|R\|_1 \ge \frac{3}{2}\lambda_p M \ge 2M\bigl(1 + \frac{2(\lambda_p - 1)h}{d}\bigr) \ge a(v_C - d)$; induction closes $N \ge 1$, and $\frac{1}{2}\lambda_p M \ge 2$ closes $N = 0$.
  \item For $p = 1$ ($C$ a cross-polytope): every $R_i$ avoids $x, y, z$ and doubles $q_i := |V(R_i) \cap V(C)| - d \in [0, d - 3]$ remaining pairs of $C$. Charging each opposed block of $C$ to one opposing unit of some $R_i$ gives $t_i \le 2^{q_i}$ ($\sum t_i \le 2^{d - 3}$), $F = 2M + \sum(\|R_i\|_1 - 2t_i)$, and $v(Z) - d \le d + \sum(v_i - d) - \sum q_i$. With $a_* := \frac{2M - 2}{d} \ge a$, convexity gives $2(2^q - 1) \le a_* q$ on $[0, d - 3]$ (since $2d(2^{d - 3} - 1) \le (d - 3)(2^d - 2)$ for $d \ge 4$), yielding $2M - 2 - 2\sum(t_i - 1) \ge a(d - \sum q_i)$ whether $\sum q_i \le d$ or $\sum q_i > d$.
  \end{itemize}
\end{itemize}
Since $H_d < 2 + 16\sum_{p \ge 2}\frac{1}{2^p - 1} = 11.7071\dots < 11.71$, converting $e = \frac{d}{2}F$, applying Lemma~\ref{lem:amplification}, and invoking Theorem~\ref{thm:doubling} on $\nabla K_{r + 1}^{(r)}$ completes Theorem~\ref{thm:main-barriers}(3).
\end{proof}

\subsection{Unrestricted \texorpdfstring{$K_4^{(3)}$}{K4(3)} Barrier \texorpdfstring{$\frac{1087}{164}$}{1087/164} and Nonadjacent-Singularity Barriers}\label{subsec:k43-1087}

Let $G = (\calT_1, \calT_2)$ be a nonempty ridge-connected simple closed $K_4^{(3)}$-trade. Split each vertex into one copy per component of its dual star, write $P$ for simple pairs and $\widetilde{P}$ for pair-link cycles, and locally unpinch each link $\lk(w)$ into a connected closed triangulated surface $S_w$ on $s_w$ vertices with Euler characteristic $\chi_w = 2 - \beta_w \le 2$ and $3(s_w - \chi_w)$ edges. Set $B := \sum_w \beta_w$, $g := \widetilde{P} - 4v + 10$ (bounding the generic $4$-stress dimension of the simple $1$-skeleton by Fogelsanger's theorem~\cite{Fogelsanger1988,CruickshankJacksonTanigawa2024}), and $f := e - 6v + 24$. Normalized Euler gives
\begin{equation}\label{eq:k43-euler}
e \;=\; 2\widetilde{P} - 2v + B \;=\; 6v - 20 + B + 2g,
\qquad
f \;=\; B + 2g + 4.
\end{equation}
Transporting the $4$ block positions across shared triples defines a local holonomy group $\Pi_w \le S_3$ factoring through $\pi_1(S_w)$, with $o_w \in \{1, 2, 3\}$ orbits. Call $w$ \emph{singular} if $\beta_w > 0$, type~$A$ if $o_w = 2$, type~$T$ if $o_w = 1$, and put $L := \sum_w(3 - o_w) \le B$. Form the \emph{omitted-position multigraph} $\calM_{\mathrm{omit}}$ (retaining both edge slots per pair-link cycle, $3v - L$ vertices). Each omitted actual vertex $w$ forms a generically $3$-rigid piece, and pieces glue along triangles across at most $4$ initial motions, so the generic $3$-stress dimension $\sigma$ of $\calM_{\mathrm{omit}}$ satisfies
\begin{equation}\label{eq:omitted-multigraph}
\sigma \;\le\; 2\widetilde{P} - 3(3v - L) + 24,
\qquad\text{hence}\qquad
v \;\le\; 2g + 3L - \sigma + 4.
\end{equation}

\begin{lemma}[Evaluation Lemma, $3$-Spoke Cone Lift, and Local Pivot Lemma]\label{lem:k43-tools}
\leavevmode
\begin{enumerate}[label=(\arabic*),nosep]
\item \emph{(Evaluation Lemma.)} An $m$-dimensional real space $\calM$ of symmetric matrices with $k := \max_{x}\dim\{Mx : M \in \calM\}$ satisfies $m \le \frac{k(k + 1)}{2}$ (for $m = 1, \dots, 6$, $k \ge 1, 2, 2, 3, 3, 3$, so $k \ge \frac{33}{56} + \frac{2}{5}m$).
\item \emph{($3$-spoke cone lift.)} Every singular vertex $w$ ($\beta_w > 0$) supports $3$ equilibrium $4$-stresses on the cone over $\lk(w)$ with linearly independent spoke restrictions in a generic placement in $\R^4$.
\item \emph{(Local three-sheeted cover pivot lemma.)} At a common generic placement of $\calM_{\mathrm{omit}}$ in $\R^3$, assign each omitter $w$ a stress space of $S_w$ of dimension $3\min(\beta_w, 2)$ satisfying equilibrium \emph{separately at each normalized vertex of $S_w$}. After any restriction to subspaces, call a slot \emph{active} for piece $w$ if some stress in $w$'s subspace is nonzero there. Whenever any active slot meets a vertex $x$ with $\chi_x > 0$, some active slot at $x$ is active for at most $3$ pieces.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) At a generic maximizing $x$ ($W := \{Mx\}$, $\dim W = k$), perturbing $x \mapsto x + ty$ shows every $M \in \calM$ with $Mx = 0$ satisfies $\operatorname{im} M \subseteq W$, hence acts symmetrically on $W$ while killing the nonzero vector $\operatorname{pr}_W(x)$, giving $\dim\ker \le \frac{k(k - 1)}{2}$ and $m \le \frac{k(k + 1)}{2}$.

(2) The unsplit link graph $G_w$ on $n$ neighbours has generic $3$-stress dimension $m = 3(s_w - n + \beta_w) \ge 3$. If $m \ge 6$, part~(1) gives $k \ge 3$. If $m = 3$, then $S_w$ is an unpinched $\R P^2$; its spherical double cover is $3$-colourable with a deck-fixed colour class, ruling out $K_6$ in $G_w$ (else $K_5$ lifts to a $10$-vertex, $20$-edge planar bipartite graph, exceeding $2 \cdot 10 - 4 = 16$). If $k = 2$, the $1$-dimensional kernel at generic $h$ would be spanned by a rank-$1$ matrix $\pm z z^{\mathsf T}$ supported on a $5$-clique of $G_w$, contradicting generic $h \notin \bigcup z^\perp$. Placing $w$ at $0 \in \R^4$ and neighbours at $(q_i, 1)/h_i$ lifts $M = (-\sigma_{ij})$ to $h_i h_j \sigma_{ij}$ on link edges and $h_i(Mh)_i$ on spokes.

(3) Pulling back the $6$ rigid motions of $\R^3$ bounds the normalized rank of $S_w$ by $3s_w - 6$, supplying $\ge 3\beta_w$ normalized stresses. For $x$ with $\chi_x > 0$, form the unbranched $3$-sheeted cover of $S_x$ tracking one distinguished position per triangle (each component has $\chi > 0$). Over each normalized vertex of $S_x$, one lift is \emph{left} and two are \emph{right} (the two slots of that pair cycle at $x$). Retaining lifted edges joining left $w$ to right slot $(xy, \text{omit } w)$ whenever active for piece $w$ yields a simple bipartite graph embedded in the cover whose right degrees count active pieces. At any nonisolated left vertex, equilibrium of a single nonzero normalized stress before copy identification forces $\ge 4$ incident edges (distinct original neighbour names). On any nonempty component embedded in a $\chi > 0$ surface, $E \le 2V - 2\chi < 2V$ forces a right vertex of degree $1, 2,$ or $3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-barriers}(4)]
Initialize each piece $w$ with dimension $3\min(\beta_w, 2)$ and repeatedly pivot on an active slot at a $\chi > 0$ vertex used by $\le 3$ pieces (Lemma~\ref{lem:k43-tools}(3)), saving one stress and zeroing that slot on all pieces (losing $\le 3$ total dimensions per saved stress). When pivoting ends, let $X$ be the endpoints of all still-active slots (every $x \in X$ has $\chi_x \le 0$). Count type-$A$ and type-$T$ vertices outside $X$ as $a, j$, and type-$A$, type-$T$, and $3$-orbit vertices inside $X$ as $b, t, h$; then $L = a + b + 2j + 2t$ and $B \ge L + b + 2h$. Let $R, U, Z$ sum residual dimensions $r_w \in \{0, \dots, 6\}$ over $w \notin X$, $w \in X$ of type~$T$, and $w \in X$ outside type~$T$; let $d, p, q$ count simple pairs within $X$ of types $TT$, $T$--non-$T$, non-$T$--non-$T$ ($A_0 := 2d + p$, $C_0 := 2q + p$), let $D$ count all simple $TT$ pairs, and let $\ell$ be the generic $3$-stress dimension of the full induced sheet multigraph on $X$. Then
\begin{equation}\label{eq:sheet-bounds}
\ell \;\ge\; d, \qquad
\ell \;\ge\; A_0 + C_0 - 3t - 6b - 9h, \qquad
\sigma \;\ge\; L + b + 2h - \frac{R + U + Z}{3} + \ell + D - d.
\end{equation}
Projecting each piece's residual support to original neighbour names in $X$ preserves distinct edges (pair $xy$ determines triple $wxy$) and cannot raise rigidity rank; since a simple $n$-vertex graph has $3$-stress dimension $\le \binom{n - 3}{2}$ and every $x \in X$ has $\ge 4$ neighbours in $X$, ranks $r_w = 1$, $2$--$3$, $4$--$6$ require $n_w \ge 5, 6, 7$, giving
\begin{equation}\label{eq:degree-bounds}
A_0 \;\ge\; 4t + \frac{U}{2}, \qquad
C_0 \;\ge\; 4(b + h) + \frac{Z}{2}, \qquad
U \;\le\; \frac{6}{7}A_0, \qquad
Z \;\le\; \frac{6}{7}C_0.
\end{equation}
Deleting one endpoint per $TT$ pair gives an independent set of $\ge t + j - D$ type-$T$ vertices ($g \ge 3(t + j) - 3D$). Next, cone each outside centre $w \notin X$ with $r_w > 0$ only over its projected residual graph in $X$ (disjoint spoke sets, contributing $k_w \ge \frac{33}{56} + \frac{2}{5}r_w$ by Lemma~\ref{lem:k43-tools}(1)), then take a random-order independent set among the remaining $a', j'$ outside $A, T$ centres ($2m' \le 6a' + 3j' + \sigma - \ell$; each vertex of degree $i$ survives with probability $\frac{1}{i + 1} \ge \frac{14 - i}{56}$, adding $\ge \frac{3}{56}(8a' + 11j' - \sigma + \ell)$ disjoint-spoke directions; restoring each removed centre costs $\le \frac{33}{56}$, already covered). Thus
\begin{equation}\label{eq:cone-bounds}
g \;\ge\; 3(t + j) - 3D, \qquad
g \;\ge\; \frac{3}{56}(8a + 11j - \sigma + \ell) + \frac{2}{5}R.
\end{equation}
In $164(B + 2g) - 103(2g + 3L - \sigma)$, applying $B \ge L + b + 2h$, $112$ times the second bound of~\eqref{eq:cone-bounds}, $10$ times the first, $97$ times the third bound of~\eqref{eq:sheet-bounds}, $67(D - d) \ge 0$, $54(\ell - d) + 49(\ell - A_0 - C_0 + 3t + 6b + 9h) \ge 0$, and $\frac{213}{4}, \frac{81}{4}, 6, \frac{89}{4}$ times the four gaps of~\eqref{eq:degree-bounds} leaves the exact nonnegative remainder
\[
162h + \frac{73}{14}d + \frac{2}{7}p + \frac{271}{14}q + \frac{7}{24}U + \frac{1}{24}Z + \frac{187}{15}R \;\ge\; 0.
\]
Hence $164f \ge 103v$ by~\eqref{eq:k43-euler}--\eqref{eq:omitted-multigraph}, i.e.\ $e \ge \frac{1087}{164}v - 24$. Lemma~\ref{lem:amplification} gives $e \ge 4 + \frac{1087}{164}(v - 4)$, and Theorem~\ref{thm:doubling} on $\nabla K_4^{(3)}$ proves $\dabsr{3}(K_4^{(3)}) \ge \frac{1087}{164}$ (endpoint inadmissible).
\end{proof}

\begin{proposition}[Nonadjacent and Separated Singularities for $K_4^{(3)}$]\label{prop:k43-nonadj}
Let $G$ be a ridge-connected simple closed $K_4^{(3)}$-trade whose vertex links are connected closed surfaces (no pinches), and set $\varphi := e - 7v + 24$.
\begin{enumerate}[label=(\arabic*),nosep]
\item \emph{(Nonadjacent singularities via bipartite rigidity.)} Suppose all singular vertices ($\beta_w > 0$) are pairwise nonadjacent (their neighbourhoods may overlap). Let $\rho_w$ be the generic $3$-stress dimension of the subgraph of edge slots of piece $w$ shared with at least one other singular piece, and set $\rho := \sum_w \rho_w$. Then $\varphi \ge 4B - 3L - \frac{\rho}{2} \ge B - \frac{\rho}{2}$ (so exact slope~$7$ holds whenever $\rho \le 2B$, e.g.\ when each shared-slot graph is $3$-degenerate or each singularity shares $\le 4$ neighbours with all others), and unconditionally
\[
e \;\ge\; \frac{62}{9}v - 24,
\qquad\text{and}\qquad
e \;\ge\; \frac{104}{15}v - 24 \quad\text{if all singular links are }\R P^2.
\]
\item \emph{(Separated singularities under hypothesis~(H).)} If $Y$ is a set of singular vertices with pairwise disjoint closed neighbourhoods whose neighbours $N(Y)$ all have sphere links, and \textbf{(H)} every adjacent pair inside $N(Y)$ is an edge of some $S_w$ ($w \in Y$), then $\varphi \ge B_0 - 3L_0 + \frac{3}{2}\#\{w \in Y : \chi_w = 1\} + \frac{5}{2}\#\{w \in Y : \chi_w \le 0\}$ (where $B_0, L_0$ sum over $u \notin Y$). In particular, if $Y$ contains all singularities and satisfies~(H), then $e \ge 7v - 24$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Take full $3\beta_w$-dimensional piece stress spaces on all singular pieces and independent generic weights $(c_w, d_w) \in \R^2$. If $\sum_w c_w\eta_w = \sum_w d_w\eta_w = 0$, then at every spherical vertex $x$, each sheet of the $3$-sheeted cover of $S_x$ carries a planar bipartite graph satisfying the $(2, 2)$-bipartite equilibrium equations of Kalai, Nevo, and Novik~\cite[Theorem~4.1]{KalaiNevoNovik2016} (with generic $2$-vectors $(c_w, d_w)$ on the left and projected directions $p(y) - p(x)$ on the right; absence of pinches keeps names distinct). Since planar bipartite graphs are generically $(2, 2)$-stress free, every entry vanishes, proving injectivity. Projecting onto unshared coordinates (rank $3B - \rho$) and applying the same map to shared-only stresses (dimension $\ge \rho/2$) yields $\sigma \ge 3B - \rho/2$ (and $\sigma \ge \frac{3}{2}B$), whence $\varphi \ge B + \sigma - 3L \ge 4B - 3L - \rho/2$. With $N$ nonadjacent singularities, Lemma~\ref{lem:k43-tools}(2) gives $g \ge 3N$, yielding $9f - 8v \ge 2g + 21B - 24L + 4 \ge 4$ and (for $\R P^2$ links, $B = L = N$) $15f - 14v \ge 2(g - 3N) + 4 \ge 4$.

(2) Deleting blocks meeting $Y$ leaves a connected outside dual graph; by minimality of $e - 3v$ and~(H), each outside disk $D_x$ ($x \in N(w)$) has no interior vertex in $N(Y)$ and no boundary chord. Taking two copies of the outside omitted-position graph matched on $N(Y)$ with jump motions $J_{w, [i]}$ at each $w \in Y$ glues each $D_x^+ \cup D_x^-$ into a generically $3$-rigid sphere, bounding the kernel by $48$ and yielding $18(v - a) - 6L_0 + 6b - 9n - (4(P - n) - 6(n - X)) \le 48$, which rearranges to $2\varphi \ge 2B_0 - 6L_0 + \sum_{w \in Y}(s_w - 14 - 8\chi_w + 6(1 + o_w))$ (with $s_w \ge 7$ on every singular $2$-face-colourable surface). (Without~(H), doubled-disk coincidences can enlarge the kernel; e.g.\ a $140$-vertex trade with $5$ chords has kernel $72 > 53$ while still satisfying $\varphi = 160$.)
\end{proof}

\section{Companion Graph-Clique Extensions in the Shared Lean Library}\label{sec:clique-companion}

To document the remaining two graph-clique extension modules included in the accompanying Lean~4.37.0 library (\nolinkurl{MixedExactGap.lean} and \nolinkurl{LinearStripAbsorber.lean}, building on our companion resolution $\dabs(K_q) = q$~\cite{Kurz2026}), we record both theorems briefly.

\begin{proposition}[All-$q$ Mixed-Trade Gap and Linear-Order Clique Absorbers; Lean~4.37.0]\label{prop:clique-companion}
\leavevmode
\begin{enumerate}[label=(\arabic*),nosep]
\item \emph{(Exact all-$q$ mixed-trade gap; \nolinkurl{MixedExactGap.lean}.)} For every $q \ge 4$ and every nonempty disjoint edge-connected simple closed $K_q$-trade $G = (V, E)$ containing a positive block that shares fewer than $q - 1$ vertices with every opposite block ($b > 0$),
\[
2e(G) - 2qv(G) \;\ge\; q(q - 7),
\]
attained with equality for every $q \ge 4$ by explicit $b = 1$ parametric families ($v = q + 2 + 2(q - 1)(q - 2)$, $e = (4q - 5)\binom{q}{2}$, as well as the $v = q + 2 + 2(q - 1)^2$ family). Consequently, every extremizer of $e(G) = q(v(G) - 2)$ is purely twin-paired ($b = 0$) for all $q \ge 4$.
\item \emph{(Linear-size dense $K_q$-absorbers; \nolinkurl{LinearStripAbsorber.lean}.)} For every $q \ge 3$ and every integer $k \ge 1$, every $K_q$-divisible graph $L$ with $m$ edges admits a $K_q$-absorber $A$ with independent root set $V_L$, $m_2(A, V_L) \le q + \frac{1}{k}$, and at most $C_q(m + 1)k$ nonroot vertices (optimal in both $m$ and $k$ on $L(q, m)$).
\end{enumerate}
\end{proposition}

\begin{proof}[Proof overview]
(1) For $q \in \{6, 7, 8\}$ this is proved in~\cite{Kurz2026}. For $q \in \{4, 5\}$, reading equality in the multiset twin-merge induction~\cite{Kurz2026} forces every shared external symbol to appear in two parts, every larger projected part to be tight with $s_i = 2$ shared symbols (separated from any $2$-block part by mod-$d$ degree balance), and every block to lift to an opposite twin; hence mixed trades cannot be tight ($w(F) = 2v - 4$), yielding $2e - 8v \ge -12$ ($q = 4$) and $2e - 10v \ge -10$ ($q = 5$). For $q \ge 9$, substituting $L \ge 2|V \setminus X| + P + B_*/2$~\cite{Kurz2026} reduces the bound to $db + P + B_*/2 - 2|X| \ge q - 7$; $b = 1$ is direct, and for $b \ge 2$ replacing nonsingleton credits by $g(x, A) := 1 - \frac{2}{\max(1, h)} + \frac{u(x, A)}{2}$ gives every residual block total credit at least $1 + \frac{q - 7}{b}$. Enlarging $d \times (d - 1)$ (or $d \times d$) star-cancelling twin arrays on residual blocks $+(C \cup \{a, b\}), -(C \cup \{x, y\})$ attains exact equality for all $q \ge 4$.

(2) Using $q + 2$ anchors gives a signed integral $K_q$-decomposition of $L$ of $\ell^1$-norm $O_q(m)$, hence an initial absorber $A_0$ of size $O_q(m)$. Replacing exponential star trees in~\cite{Kurz2026} by constant-width $w = (q - 1)(q - 2)$ height-$h$ bipartite cyclic-shift strip star transformers ($O_q(h)$ vertices, $m_2 \le q + \frac{1}{2(h - 1)}$ via $w$ disjoint identity-matching paths) yields $O_q((m + 1)k)$ nonroot vertices at density $q + 1/k$ (taking $k = \lceil 1/\varepsilon \rceil$ gives $q + \varepsilon$).
\end{proof}

\section{Lean 4.37.0 Scope, Deterministic Verification, Open Problems, and Disclosure}\label{sec:verification}

\subsection{Exact Lean 4.37.0 Formalization Scope}

The companion Lean~4.37.0 library \texttt{DKPAbsorberBarrier} (version~2.0, in \texttt{lean/}) comprises $66{,}649$ lines across $30$ library modules ($64{,}710$ lines) and $4$ top-level files (\nolinkurl{DKPAbsorberBarrier.lean}, \nolinkurl{PalomarSolution.lean}, \nolinkurl{Audit.lean}, and the Mathlib-only statement stub \nolinkurl{PalomarChallenge.lean}, totaling $1{,}939$ lines), every file beginning with a Lean~4 \texttt{module} header. It passes all five verification gates of \texttt{lean/verify\_all.sh}: source hygiene ($0$ \texttt{sorry} in proofs, $0$ \texttt{admit}, $0$ \texttt{native\_decide}), \texttt{lake build --wfail} ($0$ warnings, $0$ errors), \texttt{leanchecker} kernel replay across all built modules, axiom audit across all $266$ audited declarations ($217$ core declarations plus $49$ Palomar solution twins) depending strictly on \texttt{[propext, Classical.choice, Quot.sound]}, and $49/49$ statement comparator matches.

To keep the boundary between kernel-checked Lean theorems and paper-only theorems strictly explicit, Table~\ref{tab:lean-scope} records the exact attribution and scope boundary of every v2.0 extension module alongside the core graph-clique baseline (\nolinkurl{DAbsAllQ.lean}). In particular, \emph{none} of the six extension modules formalizes the general $r$-uniform overlap-cycle theorem (Theorem~\ref{thm:main-cycles}(2)--(3)), the $K_{s,s} < s$ refutation (Theorem~\ref{thm:main-barriers}(1)), the hypergraph clique/degeneracy scaling (Theorem~\ref{thm:main-barriers}(2)), the asymptotic unrestricted simplex lower bound (Theorem~\ref{thm:main-barriers}(3)), or the unconditional $K_4^{(3)} \ge \frac{1087}{164}$ lower bound (Theorem~\ref{thm:main-barriers}(4)); all of those are proved on paper in Sections~\ref{sec:cycles}--\ref{sec:simplex} and cross-checked computationally below.

\begin{table}[ht]
\centering
\caption{Exact Lean~4.37.0 formalization scope and explicit boundaries for the library \texttt{DKPAbsorberBarrier}.}
\label{tab:lean-scope}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}@{}}
\toprule
Lean module & Exact kernel-checked attribution & Boundary of attribution \\
\midrule
\nolinkurl{PendantEdgeDichotomy.lean} & General motif gcd divisibility, $F$-absorbers, rooted/ordinary tests, $\dabsr{r}(F) = m_r(F)$ for all $r \ge 2$ with a pendant edge meeting the rest at one point, attainment if $m_r(F) > \frac{1}{r - 1}$, paw graph attainment at~$2$ (\texttt{dAbsF\_eq\_mr}, \texttt{admissible\_dAbsF}, \texttt{dAbsF\_paw}, \texttt{paw\_admissible\_two}). & Every overlap-cycle edge meets the rest at $2\ell \ge 2$ points; private vertices do not imply a pendant edge. Does not prove overlap-cycle thresholds. \\
\midrule
\nolinkurl{CycleDensityBarrier.lean} & Simple graph cycles $C_b$ ($b \ge 3$): $\dabs(C_b) = \frac{b}{b - 2}$, every admissible value strictly larger, every positive slack works (\texttt{dAbsCycle\_eq\_all\_l}, \texttt{admissibleCycle\_gt\_all\_l}, \texttt{admissibleCycle\_add\_eps}, \texttt{closed\_cycle\_trade\_sharp\_bound}). & Edges are pairs ($r = 2$); Lean parameter $\ell$ denotes cycle length $b$. Does not formalize $r \ge 3$ indexed trades, the general closed-walk lemma, sliding chains, or intersecting bundles. \\
\midrule
\nolinkurl{EvenBipartiteBarrier.lean} & Simple graph $K_{2,t}$ for \emph{all} $t \ge 2$ (both even and odd $t$): $\dabs(K_{2,t}) = 2$ with strict non-attainment (\texttt{dAbsK2t\_eq\_two}, \texttt{admissibleK2t\_gt\_two}, \texttt{admissibleK2t\_add\_eps}). & Covers $K_{2,t}$ only ($t = 2$ is $C_4$). Does not cover $K_{s,t}$ ($s \ge 3$), $K_{s,s} < s$, or overlap cycles. \\
\midrule
\nolinkurl{MixedExactGap.lean} & Nonempty disjoint edge-connected simple graph $K_q$-trades ($q \ge 4$): $b > 0 \implies 2qv + q^2 \le 2e + 7q$, purity at $qv = e + 2q$, and $b = 1$ equality witness (\texttt{closed\_kq\_trade\_mixed\_exact\_all\_q}, \texttt{closed\_kq\_trade\_pure\_of\_eq\_sharp\_all\_q}, \texttt{mixed\_trade\_exact\_gap\_sharp\_all\_q}). & Applies to graph $K_q$-trades ($q \ge 4$); witness statement imposes no minimality. \\
\midrule
\nolinkurl{LinearStripAbsorber.lean} & Graph cliques $K_q$ ($q \ge 3$): bounded-norm integral decomposition on $q + 2$ extra points, density $q + 1/k$, at most $C_q(m + 1)k$ new points for $k \ge 1$ (\texttt{exists\_linear\_dense\_kq\_absorber}). & Graph cliques only; does not cover hypergraph strips or random-reserve embedding theorems. \\
\midrule
\nolinkurl{SimplexHypergraphBarrier.lean} & Cross-polytope decompositions and booster density $\le 2^r - 1$, chain averaging \emph{assuming} step inequalities and coverage, conditional arithmetic eliminations ($\frac{56}{9}, \frac{19}{3}, \frac{21}{2}, 2^r - 1$, holonomy defect), and doubling surplus arithmetic. & Conditional on geometric/rigidity hypotheses proved on paper; no unconditional hypergraph simplex lower bound or overlap-cycle threshold follows from this module alone. \\
\midrule
\nolinkurl{DAbsAllQ.lean} (plus 23 core modules) & Baseline resolution of Conjecture~11.3: $\dabs(K_q) = q$ for all $q \ge 3$, strict non-attainment, full admissible ray $(q, \infty)$ (\texttt{dAbs\_eq\_all\_q}, \texttt{admissible\_gt\_all\_q}, \texttt{admissible\_q\_add\_eps}). & Simple graph cliques $K_q$ ($r = 2, q \ge 3$); companion to~\cite{Kurz2026}. \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Deterministic Verification Suite}

Except for the four finite numerical maxima $\frac{318}{109}, \frac{53}{14}, \frac{227}{49}$ in Theorem~\ref{thm:main-barriers}(1) and $\frac{230}{13}$ in Proposition~\ref{prop:k53} (which are certified by exact integer max-flow and exact $2^{18}$ subset zeta transforms), all paper results in Sections~\ref{sec:pendant}--\ref{sec:clique-companion} are self-contained mathematical proofs. Running \texttt{bash verify/verify\_all.sh} executes ten deterministic suites (standard-library Python under \texttt{python3 -B -W error} plus exact C++17 Dinic max-flow):
{\raggedright
\begin{enumerate}[label=(\arabic*),nosep]
\item Suites~1--4 (\nolinkurl{verify_dkp_core.py}, \nolinkurl{verify_q4_q5_local.py}, \nolinkurl{verify_q4_q5_trades.py}, \nolinkurl{verify_all_q_rank_and_upper.py}): core graph-clique trade, multiset exhaustion, $\F_p$-rank, and upper-bound checks.
\item Suites~5--9 (\nolinkurl{verify_mixed_and_strips.py}, \nolinkurl{verify_cycles_and_bipartite.py}, \nolinkurl{verify_hypergraph_and_simplex.py}, \nolinkurl{verify_degeneracy_and_129_20.py}, and \nolinkurl{verify_pendant_bipartite_and_barriers.py}): parametric $b = 1$ mixed-trade witnesses ($q = 4..14$), $335{,}160$ credit profiles, linear strip transformers, octahedra and Euler-tour $C_b$/$K_{2,t}$ absorbers, $2^{18}$ zeta transform of the $K_5^{(3)}$ suspension ($\frac{230}{13}$ rooted / $\frac{239}{15}$ ordinary), exact rational elimination for $K_4^{(3)} \ge \frac{1087}{164}$ and $K_5^{(4)} \ge \frac{3589}{328}$, $H_d < 11.71$ ($d = 4..512$), $3$-spoke cone ranks, pendant-edge exact-attainment absorbers, $K_{s,s}$ exact max-flow cuts ($\frac{38}{13}, \frac{318}{109}, \frac{53}{14}, \frac{227}{49}$), $K_{s,s}$ cluster sweeps, and $K_4^-$ Kotzig tubes.
\item Suite~10 (\nolinkurl{verify/overlap_cycles/run_overlap_cycles.sh}): exact finite verification of the overlap-cycle theory (using exact integer Dinic max-flow rather than floating-point LP): $1{,}000$ brute-force vs.\ max-flow comparisons, exact girth-based walk optima on $K_4, K_{3,3}$, cube, Petersen, Heawood, dodecahedron, and M\"obius--Kantor plus the $21$-vs-$20$ bridge counterexample, $864{,}668$ exhaustive edge-copy permutations and $18{,}000$ random bridgeless cubic transition systems, $72$ sharp trades and $14{,}400$ abstract incidence systems, charge-table verification through $b = 10{,}000$, the $9$-point non-expanded $K_{3,3}$ trade, boundary obstructions and nonemptiness parity reductions, $324$ sliding-chain overlap stress tests at exact $D$, and full overlap-cycle absorbers verified across every ordinary seed edge via exact integer residual transshipment (confirming, e.g., exact combined maxima $\frac{43}{71} > \frac{3}{5}$ at $(5, 2, 3), t = 2$, $\frac{163}{271} > \frac{3}{5}$ at $(5, 2, 3), t = 8$, $\frac{82}{163} > \frac{1}{2}$ at $(7, 3, 3)$, $\frac{75}{49} > \frac{3}{2}$ at $(4, 2, 3)$, and $\frac{1365}{2309} > \frac{13}{22}$ at $(4, 2, 13)$).
\end{enumerate}
}

\clearpage
\subsection{Open Problems and Disclosure}

\paragraph{Open problems.}
Four natural problems remain open:
\begin{enumerate}[label=(\arabic*),nosep]
\item \emph{Exact unrestricted simplex threshold:} Close $\frac{1087}{164} \le \dabsr{3}(K_4^{(3)}) \le 7$, $\frac{3589}{328} \le \dabsr{4}(K_5^{(4)}) \le 15$, and $\frac{d}{d + H_d}2^r \le \dabsr{r}(K_{r + 1}^{(r)}) \le 2^r - 1$ ($r \ge 5$). Is $\dabsr{r}(K_{r + 1}^{(r)}) = 2^r - 1$ unconditionally?
\item \emph{Unrestricted overlap-cycle boundary at $r = 2\ell$ ($\ell \ge 2$):} Determine exact unrestricted values of $\dabsr{2\ell}(C_b^{(2\ell, \ell)})$, starting with the small cases $(4, 2, 3) \ge \frac{3}{2}$, $(4, 2, 4) \ge 1$, $(4, 2, 5) \ge \frac{5}{6}$, and $(4, 2, 13) \ge \frac{3}{5}$ (and tight hypergraph cycles $C_b^{(r), \mathrm{tight}}$ with $\ell = r - 1$).
\item \emph{Finite-$q$ hypergraph cliques and Steiner trade volumes:} Close $\frac{66}{5} \le \dabsr{3}(K_5^{(3)}) \le \frac{230}{13}$ and $36 \le \Ddeg(K_5^{(3)}) \le 48$, and determine exact values of $\nu_t(k)$ for $t \ge 3$.
\item \emph{Balanced bipartite graphs and the diamond:} Determine exact values of $\dabs(K_{3,3}) \in [\frac{9}{4}, \frac{318}{109}]$, $\dabs(K_{s,s}) \in [\frac{2s^2}{3s - 1}, s)$ ($s \ge 3$), and $\dabs(K_4^-) \in [2, 3]$.
\end{enumerate}

\paragraph{AI-assistance and verification disclosure.}
AI systems assisted with proof discovery, Lean~4 formalization, and drafting; the author has not manually verified every line of the proofs. Correctness of the Lean-formalized theorems listed in Table~\ref{tab:lean-scope} is independently guaranteed by the Lean~4.37.0 kernel, while paper-only hypergraph theorems have not yet undergone external human peer review.

\FloatBarrier

{\small\raggedright

}

\end{document}